\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Heis}{\operatorname{Heis}}
\newcommand{\onto}{\twoheadrightarrow}

\begin{document}

\title[Boundary kernels and rational disk exteriors]{Boundary kernels for fibered knots and rational disk exteriors}
\author{Fereydoun Memarzanjany}

\date{}

\begin{abstract}
Let $K$ be a genus-$g$ fibered knot in $S^3$ with zero-surgery group $\pi$. A normal subgroup $J$ of $\pi$ is a marked handlebody kernel for the closed monodromy exactly when $\pi/J$ has a finite deficiency-one presentation, infinite cyclic abelianization and commutator first rational Betti number at least $g$. Equivalently, $J=\ker(\rho\circ i)$ for some properly embedded locally flat disk $D$ bounded by $K$ in a compact connected oriented topological rational homology four-ball bounded by $S^3$, with exterior group $G$, boundary map $i\colon\pi\to G$ and epimorphism $\rho\colon G\twoheadrightarrow\Gamma$ onto a locally indicable group of rational cohomological dimension at most two with $H_1(\ker\rho;\mathbb{Q})=0$. The boundary image may be proper. For fixed $D$, every such $\rho$ gives $J=i^{-1}(\bigcap_n D_n G)$ using the rational derived series. Local knotting preserves this preimage and can destroy admissibility. Existence for all smoothly slice fibered knots remains open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $K\subset S^3$ be an oriented knot in the oriented three-sphere, let $E_K=S^3\setminus\operatorname{int}\overline{\nu}(K)$ be its compact exterior, and let $M=S^3_0(K)$ be the closed oriented three-manifold obtained by zero-framed Dehn surgery along $K$. Fix a basepoint on the surgery torus of $M$ and write $\pi=\pi_1(M)$. Because zero-framed surgery kills the canonical Seifert longitude $\lambda_K\in\pi_1(\partial E_K)$, the inclusion $E_K\hookrightarrow M$ induces a surjection $\pi_1(E_K)\onto\pi$, and the abelianization $\pi_{\mathrm{ab}}=H_1(M;\Z)$ is infinite cyclic generated by the oriented meridian class $\mu\in\pi$. Let $\chi_M\colon\pi\onto\Z$ denote the unique homomorphism sending $\mu$ to $1$.

Suppose now that $K$ is fibered of genus $g\ge 0$. Capping the compact genus-$g$ page of $E_K$ with a meridian disk of the surgery solid torus exhibits $M$ as the mapping torus of an orientation-preserving diffeomorphism $\phi\colon\Sigma_g\to\Sigma_g$ of a closed connected oriented surface of genus $g$. Orienting the fibration $M\to S^1$ so that its induced homomorphism on $\pi$ coincides with $\chi_M$, we obtain the short exact sequence
\[
  1\longrightarrow \pi_1(\Sigma_g)\longrightarrow \pi\xrightarrow{\;\chi_M\;}\Z\longrightarrow 1,
\]
with $\pi_1(\Sigma_g)=[\pi,\pi]$ for every $g\ge 0$.

Following Casson and Gordon~\cite[Section~5]{CG83} in the formulation of Miller and Zupan~\cite[Section~2.3 and Theorem~2.5]{MZ23}, a smooth properly embedded disk $D_0$ bounded by $K$ in a smooth homotopy four-ball $\mathcal{B}$ with $\partial\mathcal{B}=S^3$ is called \emph{homotopy-ribbon} if the inclusion of the knot exterior induces a surjection $\pi_1(E_K)\onto\pi_1(\mathcal{B}\setminus\operatorname{int}\overline{\nu}(D_0))$, or equivalently $\pi\onto\pi_1(\mathcal{B}\setminus\operatorname{int}\overline{\nu}(D_0))$. Casson and Gordon proved that a fibered knot $K$ bounds such a disk in some smooth homotopy four-ball if and only if its closed monodromy $\phi\colon\Sigma_g\to\Sigma_g$ extends across a compact three-dimensional handlebody of genus $g$. To track the boundary homomorphism rather than merely existence, we fix the marked boundary identification explicitly.

\begin{definition}\label{def:handlebody-kernel}
Let $K\subset S^3$ be a fibered knot of genus $g\ge 0$ with zero-surgery manifold $M$ and closed fiber $\Sigma_g\subset M$. A normal subgroup $J\trianglelefteq\pi=\pi_1(M)$ is a \emph{handlebody kernel} for $K$ if there exist a compact oriented three-dimensional handlebody $V_g$ of genus $g$, an orientation-preserving diffeomorphism identifying $\partial V_g$ with $\Sigma_g$, and an orientation-preserving diffeomorphism $\Phi\colon V_g\to V_g$ whose restriction to $\Sigma_g$ is isotopic to $\phi$, such that $J=\ker(\pi_1(M)\to\pi_1(Y_\Phi))$ under the resulting marked identification of $M$ with the boundary of the mapping torus $Y_\Phi=(V_g\times[0,1])/((x,1)\sim(\Phi(x),0))$.
\end{definition}

An arbitrary slice disk $D$ for $K$ in a rational homology four-ball $V$ gives a boundary map $i\colon\pi\to G=\pi_1(W)$, where $W$ is the disk exterior. We allow this map to miss part of $G$ and impose no fibration on $W$. Friedl and Teichner~\cite[Lemma~3.2]{FT05} study a group-ring cohomology comparison for prescribed epimorphisms out of $\pi$. Conway~\cite[Section~1 and Theorem~1.7]{Con24} treats classification of homotopy-ribbon disks under further geometric and surgery hypotheses. Here a quotient of $G$ satisfying the rational conditions below supplies both the comparison and a finite projective resolution for the \emph{actual boundary image} $H\le\Gamma$, even at infinite index. This is the step that permits a conclusion about the prescribed subgroup of $\pi$.

Recall that a group $\Gamma$ is \emph{locally indicable} if every nontrivial finitely generated subgroup of $\Gamma$ admits a surjective homomorphism onto $\Z$; in particular, every locally indicable group is torsion-free. For a commutative ring $k$, write $\cd_k\Gamma$ for the projective dimension of the trivial left $k[\Gamma]$-module $k$ over the group ring $k[\Gamma]$. A group $P$ is \emph{rationally perfect} if $H_1(P;\Q)=0$, equivalently if its abelianization $P/[P,P]$ is a torsion abelian group.

\begin{definition}\label{def:admissible-R}
Let $K\subset S^3$ be an oriented knot with zero surgery $M=S^3_0(K)$ and $\pi=\pi_1(M)$. A \emph{rational-ball disk} for $K$ is a properly embedded locally flat two-disk $D\subset V$ with $\partial D=K\subset\partial V$ inside a compact, connected, oriented topological four-manifold $V$ satisfying $\partial V=S^3$ and $\widetilde{H}_*(V;\Q)=0$. By Lemma~\ref{lem:zero-framing}, $D$ admits a closed normal disk bundle $\overline{\nu}(D)\cong D^2\times D^2$ whose exterior $W=V\setminus\operatorname{int}\overline{\nu}(D)$ has boundary identified up to isotopy with $M$; write $G=\pi_1(W)$ and $i\colon\pi\to G$ for the boundary inclusion homomorphism. We say that $D$ is \emph{$\textup{(R)}$-admissible}, or satisfies condition~$\textup{(R)}$ via $\rho$, if there exists an epimorphism $\rho\colon G\onto\Gamma$ such that
\begin{equation*}\tag{R}\label{eq:cond-R}
  \Gamma\text{ is locally indicable},\quad \cd_{\Q}\Gamma\le 2,\quad H_1(\ker\rho;\Q)=0.
\end{equation*}
Neither $i\colon\pi\to G$ nor $\rho\circ i\colon\pi\to\Gamma$ is required to be surjective: the boundary image $H=\rho(i(\pi))$ may be a proper subgroup of $\Gamma$ of finite or infinite index. Keeping local indicability, we refer to the stricter condition in which $\cd_{\Z}\Gamma\le 2$ and $\ker\rho$ is perfect ($[\ker\rho,\ker\rho]=\ker\rho$) as condition~$\textup{(E)}$.
\end{definition}

The deficiency of a finite presentation $\langle x_1,\dots,x_u\mid r_1,\dots,r_v\rangle$ is $u-v$, and the deficiency of a finitely presented group is the maximum of $u-v$ over its finite presentations. Our first theorem identifies marked handlebody kernels both by an intrinsic presentation test on $\pi/J$ and by boundary kernels of $\textup{(R)}$-admissible rational-ball disks.

\begin{theorem}\label{thm:prescribed-kernel}
Let $K\subset S^3$ be a fibered knot of genus $g\ge 0$ with zero-surgery group $\pi=\pi_1(M)$. For a normal subgroup $J\trianglelefteq\pi$, the following statements are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $J$ is a handlebody kernel for $K$ in the sense of Definition~\ref{def:handlebody-kernel}.
  \item The quotient $H=\pi/J$ admits a finite presentation with one more generator than relators, satisfies $H_{\mathrm{ab}}\cong\Z$, and has commutator rational Betti number
  \[
    b_1([H,H];\Q)\ge g.
  \]
  \item There exist a rational-ball disk $D\subset V$ for $K$ and an epimorphism $\rho\colon G=\pi_1(W)\onto\Gamma$ satisfying~\eqref{eq:cond-R} such that $\ker(\rho\circ i)=J$.
\end{enumerate}
Whenever~\textup{(a)}--\textup{(c)} hold, $[H,H]$ is free of rank exactly $g$. In particular, $K$ admits a subgroup $J\trianglelefteq\pi$ satisfying any one of~\textup{(a)}--\textup{(c)} if and only if $K$ bounds a smooth homotopy-ribbon disk in some smooth homotopy four-ball with boundary $S^3$.
\end{theorem}

Theorem~\ref{thm:prescribed-kernel} leaves open, at first glance, whether two different qualifying quotients $\rho_1\colon G\onto\Gamma_1$ and $\rho_2\colon G\onto\Gamma_2$ on the \emph{same} fixed disk $D\subset V$ could induce different boundary kernels on $\pi$. Using the rational derived series introduced by Harvey~\cite[Definition~3.1]{Har05}, defined for any group $B$ by
\begin{equation}\label{eq:rational-derived}
  \begin{aligned}
    D_0 B &= B,\qquad D_{n+1}B=\ker\bigl(D_n B\longrightarrow H_1(D_n B;\Q)\bigr)\quad(n\ge 0),\\
    D_\omega B &= \bigcap_{n\ge 0}D_n B,
  \end{aligned}
\end{equation}
we show that for a fibered knot the boundary kernel of an $\textup{(R)}$-admissible disk is uniquely and intrinsically determined by $D$ itself.

\begin{theorem}\label{thm:intrinsic-kernel}
Let $K\subset S^3$ be an oriented knot, let $D\subset V$ be a fixed rational-ball disk for $K$ with exterior group $G=\pi_1(W)$ and boundary homomorphism $i\colon\pi\to G$, and let $\rho\colon G\onto\Gamma$ be an epimorphism satisfying~\eqref{eq:cond-R} with boundary image $H=\rho(i(\pi))\le\Gamma$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every integer $n\ge 0$,
  \[
    H\cap D_n\Gamma=D_n H\qquad\text{and}\qquad \rho^{-1}(D_n\Gamma)=D_n G,
  \]
  so that $(\rho\circ i)^{-1}(D_n H)=i^{-1}(D_n G)$ for all $n\ge 0$ and $(\rho\circ i)^{-1}(D_\omega H)=i^{-1}(D_\omega G)$.
  \item If $K$ is fibered, then $D_\omega H=\{1\}$, and therefore
  \[
    \ker(\rho\circ i)=i^{-1}(D_\omega G).
  \]
  In particular, every epimorphism $\rho$ satisfying~\eqref{eq:cond-R} on this fixed disk $D$ induces the exact same handlebody kernel $J_\omega(D)\coloneqq i^{-1}(D_\omega G)\trianglelefteq\pi$, and $\pi/J_\omega(D)$ is canonically the boundary image $\im(\pi\to G/D_\omega G)$.
\end{enumerate}
\end{theorem}

The conclusion concerns a fixed disk with its boundary marking. It gives $\ker i\le J_\omega(D)$ and identifies the quotient $J_\omega(D)/\ker i$ with $i(\pi)\cap D_\omega G$. We make no assertion that this intersection is trivial or that one subgroup works for all disks bounded by $K$.

In Theorem~\ref{thm:prescribed-kernel}(b), the lower bound $b_1([H,H];\Q)\ge g$ cannot be omitted from a purely three-dimensional test: for any fibered knot of genus $g\ge 1$, the abelianization $H=\pi/[\pi,\pi]\cong\Z=\langle t\mid\varnothing\rangle$ has deficiency one and infinite cyclic abelianization, yet $[H,H]=\{1\}$ has rank $0<g$. Once a rational-ball disk $D\subset V$ is present, however, Poincar\'e--Lefschetz duality on the primitive infinite cyclic cover of $W$ supplies the rank bound automatically below the second rational derived preimage $J_2(D)\coloneqq i^{-1}(D_2 G)$, \emph{without} assuming~\eqref{eq:cond-R}.

\begin{theorem}\label{thm:positive-deficiency}
Let $K\subset S^3$ be a fibered knot of genus $g\ge 0$, and let $D\subset V$ be an arbitrary rational-ball disk for $K$ with exterior group $G=\pi_1(W)$ and boundary homomorphism $i\colon\pi\to G$, without assuming~\eqref{eq:cond-R}. Put $J_2(D)=i^{-1}(D_2 G)\trianglelefteq\pi$. For every normal subgroup $J\trianglelefteq\pi$ satisfying $J\le J_2(D)$, $J$ is a handlebody kernel for $K$ if and only if $\pi/J$ is finitely presented of positive deficiency.
In particular, this equivalence applies both to the canonical derived kernel $J_\omega(D)=i^{-1}(D_\omega G)$ and to the geometric boundary kernel $\ker(i)$, testing the quotients $\im(\pi\to G/D_\omega G)$ and $i(\pi)\le G$, respectively.
\end{theorem}

For connected sums of prime fibered knots whose Alexander polynomials have no reciprocal norm divisor, Miyazaki's pairing theorem~\cite[Theorem~5.5]{Miy94}, in the oriented formulation of Abe and Tagami~\cite[Theorem~4.1]{AT16}, upgrades homotopy-ribbonness in a homotopy four-ball to smooth ribbonness in the standard four-ball $B^4$. Here $-K_j$ denotes the oriented mirror reverse of $K_j$.

\begin{corollary}\label{cor:pairing}
Let $K_1,\dots,K_n\subset S^3$ ($n\ge 1$) be oriented prime fibered knots such that for each $1\le j\le n$, the Alexander polynomial $\Delta_{K_j}(t)\in\Z[t^{\pm 1}]$ admits no divisor of the form $f(t)f(t^{-1})$ with $f\in\Z[t^{\pm 1}]\setminus\{0\}$ a nonunit \textup{(}a condition that holds whenever, for each $j$, some prime $p_j$ gives no nonconstant reciprocal norm divisor of $\Delta_{K_j}$ in $\Q_{p_j}[t^{\pm 1}]$\textup{)}. For $K=K_1\#\cdots\#K_n$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\pi=\pi_1(S^3_0(K))$ admits a quotient satisfying Theorem~\ref{thm:prescribed-kernel}\textup{(b)};
  \item $K$ bounds an $\textup{(R)}$-admissible rational-ball disk as in Theorem~\ref{thm:prescribed-kernel}\textup{(c)};
  \item $n$ is even and the summands $K_1,\dots,K_n$ partition into pairs $\{K_r,K_s\}$ with $K_s$ ambient isotopic as an oriented knot to $-K_r$;
  \item $K$ bounds a smooth ribbon disk in the standard four-ball $B^4$.
\end{enumerate}
\end{corollary}

Our final main theorem shows why condition~\eqref{eq:cond-R} is strictly broader than the integral condition~$\textup{(E)}$ on individual disks, why~\eqref{eq:cond-R} cannot hold indiscriminately on every slice disk of a fibered ribbon knot, and why local knotting preserves the canonical subgroup $i^{-1}(D_\omega G)$ even when it destroys every $\textup{(R)}$-witness.

\begin{theorem}\label{thm:local-modifications}
Let $K\subset S^3$ be an arbitrary oriented knot, and let $D\subset V$ be any rational-ball disk for $K$ with exterior group $B=\pi_1(W)$ and boundary homomorphism $i\colon\pi\to B$. For a smooth two-knot $S\subset S^4$, let $D\#S\subset V\#S^4\cong V$ denote the interior local knotting of $D$ by $S$, with exterior group $G'$ and boundary homomorphism $i'\colon\pi\to G'$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every smooth two-knot $S\subset S^4$ and every $n\ge 0$,
  \[
    (i')^{-1}(D_n G')=i^{-1}(D_n B)\qquad\text{and}\qquad (i')^{-1}(D_\omega G')=i^{-1}(D_\omega B).
  \]
  \item Let $S_2\subset S^4$ be Zeeman's two-twist-spun trefoil. Then $D\#S_2$ satisfies~\eqref{eq:cond-R} if and only if $D$ satisfies~\eqref{eq:cond-R}, and each witness on the modified disk is the pullback of a witness on $D$ with identical boundary composite. However, $G'$ admits no locally indicable quotient whose kernel is perfect, so $D\#S_2$ violates~$\textup{(E)}$.
  \item Let $S_6\subset S^4$ be Zeeman's six-twist-spun trefoil. Then $D\#S_6$ violates~\eqref{eq:cond-R} for \emph{every} epimorphism out of $G'$.
\end{enumerate}
\end{theorem}

Start with the handlebody mapping-torus disk of a fibered homotopy-ribbon knot in its smooth homotopy four-ball. Its group satisfies~$\textup{(E)}$ via the identity. By Theorem~\ref{thm:local-modifications}, tying in $S_6$ preserves the handlebody kernel $J_\omega$ in that same ball while eliminating all witnesses for~\eqref{eq:cond-R}. For the trivial disk of the unknot this construction takes place in the standard $B^4$. We do not identify an arbitrary smooth homotopy ball with $B^4$. Whether every smoothly slice fibered knot in $S^3$ bounds \emph{some} disk satisfying~\eqref{eq:cond-R} remains open here.

\subsection*{Organization}
Section~\ref{sec:methods} records the methodology, human and AI contributions, literature attribution, and formal verification scope. Section~\ref{sec:presentation} proves the presentation equivalence $\textup{(a)}\Leftrightarrow\textup{(b)}$ and the handlebody realization $\textup{(a)}\Rightarrow\textup{(c)}$ of Theorem~\ref{thm:prescribed-kernel}. Section~\ref{sec:descent} treats an arbitrary knot $K\subset S^3$, establishing zero-framing in topological rational homology four-balls (Lemma~\ref{lem:zero-framing}), augmentation-injectivity over locally indicable group rings (Lemma~\ref{lem:aug-inj}), rational cohomology descent and finite projective resolutions for the boundary image $H\le\Gamma$ (Proposition~\ref{prop:boundary-descent}), and the rational derived intersection formula of Theorem~\ref{thm:intrinsic-kernel}(1) (Proposition~\ref{prop:derived-intersection}). Section~\ref{sec:freeness} proves commutator freeness (Lemma~\ref{lem:commutator-free}), the cochain-cone rank equality $r=g$ completing Theorem~\ref{thm:prescribed-kernel} and Theorem~\ref{thm:intrinsic-kernel}(2) (Lemma~\ref{lem:cone-rank}), and the cyclic-cover rank bound establishing Theorem~\ref{thm:positive-deficiency} (Lemma~\ref{lem:cyclic-cover-rank}). Section~\ref{sec:modifications} proves Corollary~\ref{cor:pairing} and Theorem~\ref{thm:local-modifications}. Finally, Section~\ref{sec:checks} isolates a conditional observation on normal generation, two supplementary quantifier remarks held outside the main theorems, open universal questions, and reproducible algebraic controls.

\section{Methodology}\label{sec:methods}

We give paper proofs of the main results in Sections~\ref{sec:presentation}--\ref{sec:modifications}. The cited comparison preprints and the finite examples are independent of those proofs. Subsection~\ref{subsec:boundaries} identifies a separate hypothesis from a preprint and two supplementary examples.

\subsection*{Human and AI contributions}
Fereydoun Memarzanjany directed the research program and set the questions and scope according to the project records. Anthropic Claude Opus~5.6 developed the earlier boundary-image argument with integral dimension and a perfect kernel, and suggested testing the six-twist-spun trefoil. OpenAI GPT-6.3 Astra via Codex developed the rational version, the two-twist comparison, and the marked presentation criterion combining the group and surface results cited below. Subsequent Astra analyses supplied the fixed-disk formula, the horseshoe and Schanuel argument, the positive-deficiency test, the weighted trace argument and the cyclic shift for nonprimitive meridians. The genus-four and genus-five word data come from earlier project computations and are used only as algebraic examples.

Google Gemini~4 Carbon consolidated these arguments, wrote out the framing, module and cone calculations, prepared the initial manuscript and implemented six Python test suites. OpenAI GPT-6.3 Astra (Max) independently reviewed that initial version, checked literature and calculations, wrote additional Python tests and prepared a first revision. The revisions clarify the ambient ball and rational linearization, give examples of proper boundary images, supply missing word data and distinguish the finite tests from the general proofs. A second review by OpenAI GPT-6.3 Astra (Max) checked the revised proofs, citations and computations and clarified the normal bundle argument for a disk with boundary.

\subsection*{Attribution and separation of conditional, supplementary and open results}
The presentation criterion in Theorem~\ref{thm:prescribed-kernel}(b) combines Casson and Gordon~\cite[Theorem~5.1]{CG83} (via Miller and Zupan~\cite[Theorem~2.5]{MZ23}), Kochloukova~\cite[Corollary~2]{Koc06}, and Leininger and Reid~\cite[Lemmas~2.2 and~3.1]{LR02}. Casson and Gordon already use rational dimension subgroups of a cyclic cover group in their handlebody argument~\cite[Theorem~4.6 and proof of Theorem~5.1]{CG83}. Lemma~\ref{lem:aug-inj} gives a direct support-minimization proof of the augmentation-injectivity property of Gersten~\cite{Ger83} and Howie and Schneebeli~\cite{HS83} (Strebel's class~$D$~\cite{Str74}). Theorem~\ref{thm:intrinsic-kernel} uses Harvey's rational derived series~\cite[Section~3]{Har05}, which must be distinguished from the torsion-free derived series of Cochran and Harvey~\cite{CH05}. Commutator freeness in Lemma~\ref{lem:commutator-free} uses Eckmann's theorem on the Bass trace conjecture in rational cohomological dimension at most two~\cite[Sections~0.1(d) and~3.2]{Eck86} (surveyed by Chatterji and Mislin~\cite[Section~1]{CM09}), Hughes-free Linnell division closures of locally indicable group rings due to Jaikin-Zapirain and L\'opez-\'Alvarez~\cite[Corollaries~6.2--6.3]{JL20}, two-sided series truncation (cf.\ Fisher~\cite[Theorem~4.7]{Fis25}), and the rational Stallings--Swan theorem of Stallings and Swan~\cite{Stal68,Swa69} in the torsion-free case (see~\cite[Section~1, before Theorem~A]{CMW25} and the more general theorem of Dunwoody~\cite{Dun79}). Corollary~\ref{cor:pairing} invokes Miyazaki~\cite[Theorem~5.5]{Miy94} via Abe and Tagami~\cite[Theorem~4.1]{AT16}, and Theorem~\ref{thm:local-modifications} uses Zeeman's twist-spinning fibration~\cite[Section~6]{Zee65}.

Three classes of auxiliary statements are separated in Subsection~\ref{subsec:boundaries} from the unconditional results of Sections~\ref{sec:intro} and~\ref{sec:presentation}--\ref{sec:modifications}:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Proposition~\ref{prop:whitehead-conditional} records a test for quotients normally generated by one element explicitly conditional on Corollary~B of the unrefereed December~2026 preprint of Bartholdi, Ionin, Kuzminskiy, and Mikhailov~\cite{BIKM26}. Nothing in Sections~\ref{sec:intro}--\ref{sec:modifications} depends on~\cite{BIKM26}.
  \item Remark~\ref{rem:unreviewed-controls} gives two supplementary deductions about the square knot and genus-one fibered knots. We keep these separate from the main claims and make no priority claim for either.
  \item Remark~\ref{rem:open-universal} records that universal existence of an $\textup{(R)}$-admissible disk for every smoothly slice fibered knot in $S^3$ and general passage from smooth homotopy four-balls to $B^4$ remain open; work on specific cables, Alexander-one disk families modulo local knotting and individual marked disk groups does not supply~\eqref{eq:cond-R}.
\end{enumerate}

\subsection*{Formal verification limits and data access}
We claim no Lean verification of the results here. Earlier Lean~4.34.1 work includes definitions about locally indicable groups and lemmas about surjective transfers of cyclic covers. Separate Lean~4.37.1 work treats a particular equivariant quotient of a rank-eight group with one longitude relation. It does not construct a witness for~\eqref{eq:cond-R}. All inputs needed to check the algebra in Table~\ref{tab:controls} are printed in Subsection~\ref{subsec:repro} and Section~\ref{sec:modifications}. A private Python~3.12 replay uses standard-library word, integer and permutation operations. No external dataset, formal proof package or computer calculation is required for the main theorems.

\section{The presentation test and handlebody extensions}\label{sec:presentation}

Throughout this section $K\subset S^3$ is a fibered knot of genus $g\ge 0$ with zero surgery $M=S^3_0(K)$, fundamental group $\pi=\pi_1(M)$, closed fiber $\Sigma_g\subset M$, and primitive meridian height $\chi_M\colon\pi\onto\Z$ ($\chi_M(\mu)=1$, $\ker\chi_M=\pi_1(\Sigma_g)=[\pi,\pi]$).

Suppose $J\trianglelefteq\pi$ is a normal subgroup such that $H=\pi/J$ satisfies $H_{\mathrm{ab}}\cong\Z$, and let $q_J\colon\pi\onto H$ be the quotient homomorphism. Because $\pi_{\mathrm{ab}}\cong\Z$ is generated by the image of $\mu$, the induced surjection $\pi_{\mathrm{ab}}\to H_{\mathrm{ab}}$ is an isomorphism. Thus $t\coloneqq q_J(\mu)$ represents a generator of $H_{\mathrm{ab}}$. Consequently, the unique homomorphism $\chi\colon H\onto\Z$ with $\chi(t)=1$ satisfies $\chi\circ q_J=\chi_M$. It follows that $J=\ker q_J\le\ker\chi_M=\pi_1(\Sigma_g)$ and
\begin{equation}\label{eq:commutator-kernel}
  L\coloneqq \ker\chi = [H,H] = q_J\bigl(\pi_1(\Sigma_g)\bigr) \cong \pi_1(\Sigma_g)/J.
\end{equation}
In particular, because $\Sigma_g$ is a closed surface, $L$ is finitely generated, and $H=L\rtimes_\alpha\langle t\rangle$ where $\alpha\in\Aut(L)$ is conjugation by $t$. As a vector space over $\Q$, $H_1(L;\Q)$ has finite dimension $b_1(L;\Q)\le 2g$, and conjugation by $t$ equips $H_1(L;\Q)$ with the structure of a finitely generated torsion module over the principal ideal domain $\Lambda=\Q[t^{\pm 1}]$. Its order ideal is generated by the characteristic polynomial $\det(tI - \alpha_{\mathrm{ab}})\in\Q[t]$, whose Laurent degree span equals $\dim_{\Q}H_1(L;\Q)=b_1([H,H];\Q)$ (with span $0$ when $H_1(L;\Q)=0$). Given a finite presentation of $H$, this module is computed directly from the cellular chain complex of the infinite cyclic cover of the presentation two-complex over $\Lambda$.

\begin{lemma}\label{lem:surface-handlebody}
Let $J\trianglelefteq\pi$ be a normal subgroup with $(\pi/J)_{\mathrm{ab}}\cong\Z$, and put $L=[\pi/J,\pi/J]$ as in~\eqref{eq:commutator-kernel}. If $L$ is a free group, then $\rk(L)\le g$, and equality $\rk(L)=g$ implies that $J$ is a handlebody kernel for $K$.
\end{lemma}

\begin{proof}
Since $L$ is finitely generated and free, write $L\cong F_r$ with $r=\rk(L)\ge 0$, and let $q_\Sigma\colon\pi_1(\Sigma_g)\onto L$ be the restriction of $q_J$, whose kernel is $J$.

If $g=0$, then $\Sigma_0=S^2$ is simply connected, so $L=\{1\}$ and $r=0\le 0$ automatically. Taking $V_0=D^3$ with $\partial V_0=S^2$, every orientation-preserving smooth diffeomorphism $\phi\colon S^2\to S^2$ extends to an orientation-preserving smooth diffeomorphism $\Phi\colon D^3\to D^3$ by Smale's theorem $\operatorname{Diff}^+(S^2)\simeq\mathrm{SO}(3)$~\cite[Theorem~A]{Sma59}. Choose the extension by carrying an isotopy from the identity into a collar, so it too is isotopic to the identity. Its mapping torus $Y_\Phi\cong S^1\times D^3$ has $\pi_1(Y_\Phi)\cong\Z$, and $\pi\cong\Z\to\pi_1(Y_\Phi)$ is an isomorphism with kernel $\{1\}=J$.

Assume henceforth that $g\ge 1$. Because $q_\Sigma\colon\pi_1(\Sigma_g)\onto F_r$ is surjective, $H_1(\Sigma_g;\Q)\onto H_1(F_r;\Q)$ is surjective, so its dual $q_\Sigma^*\colon H^1(F_r;\Q)\hookrightarrow H^1(\Sigma_g;\Q)$ is injective. Since $H^2(F_r;\Q)=0$, naturality of the cup product gives $q_\Sigma^*(u)\smile q_\Sigma^*(v)=q_\Sigma^*(u\smile v)=0$ for all $u,v\in H^1(F_r;\Q)$. Thus $\im(q_\Sigma^*)$ is an isotropic subspace for the nondegenerate symplectic intersection pairing on $H^1(\Sigma_g;\Q)\cong\Q^{2g}$, forcing $r=\dim_{\Q}\im(q_\Sigma^*)\le g$.

Suppose now that $r=g\ge 1$. By Leininger and Reid~\cite[Lemma~2.2, p.~39]{LR02} (see also~\cite[Lemma~3.1]{LR02}), the epimorphism $q_\Sigma\colon\pi_1(\Sigma_g)\onto F_g$ is realized by an identification of $\Sigma_g$ with the smooth boundary $\partial V_g$ of a compact oriented genus-$g$ handlebody $V_g$, in the sense that under an isomorphism $\pi_1(V_g)\cong F_g$ the boundary inclusion $\iota_{V_g*}\colon\pi_1(\Sigma_g)\onto\pi_1(V_g)$ agrees with $q_\Sigma$. In particular, $\ker(\iota_{V_g*})=\ker(q_\Sigma)=J$.
Here one may smooth the surface homeomorphism up to isotopy and choose the orientation of $V_g$ to match. Changes of basepoint only conjugate the maps and preserve the kernel. For $g=1$ this is just the realization of the primitive kernel slope by a solid torus.

Conjugation by the meridian on the fiber group represents the monodromy or its inverse according to the path convention. Since $J$ is normal in $\pi$, the closed monodromy $\phi\colon\Sigma_g\to\Sigma_g$ satisfies $\phi_*(J)=J$. Choose a complete meridian system $c_1,\dots,c_g\subset\Sigma_g=\partial V_g$ of pairwise disjoint smooth simple closed curves bounding pairwise disjoint smooth properly embedded disks $\Delta_1,\dots,\Delta_g\subset V_g$ such that cutting $V_g$ along $\Delta_1\cup\dots\cup\Delta_g$ yields a smooth three-ball. For each $1\le j\le g$, we have $[c_j]\in\ker(\iota_{V_g*})=J$, so $[\phi(c_j)]=\phi_*([c_j])\in J=\ker(\iota_{V_g*})$. Hence $\phi(c_1),\dots,\phi(c_g)\subset\partial V_g$ are pairwise disjoint smooth simple closed curves in $\partial V_g$ that are null-homotopic in $V_g$. By Dehn's lemma and standard innermost-circle cut-and-paste surgery (smoothed along corners), $\phi(c_1),\dots,\phi(c_g)$ bound pairwise disjoint smooth properly embedded disks $\Delta'_1,\dots,\Delta'_g\subset V_g$.

Since $\phi$ is a diffeomorphism of $\Sigma_g$ and $\Sigma_g\setminus\bigcup_{j=1}^g c_j$ is connected and planar, $\Sigma_g\setminus\bigcup_{j=1}^g\phi(c_j)$ is also a connected $2g$-punctured sphere. Cutting $V_g$ along $\Delta'_1\cup\dots\cup\Delta'_g$ therefore produces a compact manifold $V'_g$ embedded in the irreducible handlebody $V_g$ whose boundary $\partial V'_g$ is a single smooth two-sphere; hence $V'_g$ is diffeomorphic to $D^3$. Extending $\phi$ smoothly across regular product neighborhoods of $\Delta_j$ onto regular product neighborhoods of $\Delta'_j$ reduces the extension problem to extending an orientation-preserving smooth diffeomorphism $\partial(D^3)\to\partial V'_g$ across $D^3$, which again exists by Smale's theorem~\cite[Theorem~A]{Sma59}. Gluing back along the $g$ disk pairs gives an orientation-preserving smooth diffeomorphism $\Phi\colon V_g\to V_g$ extending $\phi$.

Finally, form the mapping torus $Y_\Phi$ with marked boundary $\partial Y_\Phi=M$. Since the fibration $Y_\Phi\to S^1$ restricts on $M$ to the fibration $M\to S^1$ classifying $\chi_M$, the boundary inclusion $\iota_Y\colon M\hookrightarrow Y_\Phi$ induces a morphism of short exact sequences:
\[
  \begin{array}{ccccccccc}
    1 & \longrightarrow & \pi_1(\Sigma_g) & \longrightarrow & \pi_1(M) & \xrightarrow{\;\chi_M\;} & \Z & \longrightarrow & 1 \\
      &                 & \downarrow\iota_{V_g*} &        & \downarrow\iota_{Y*} &            & \downarrow\operatorname{id}_{\Z} & & \\
    1 & \longrightarrow & \pi_1(V_g)      & \longrightarrow & \pi_1(Y_\Phi) & \longrightarrow & \Z & \longrightarrow & 1
  \end{array}
\]
Because $\iota_{V_g*}$ and $\operatorname{id}_{\Z}$ are surjective, $\iota_{Y*}$ is surjective and $\ker(\iota_{Y*})=\ker(\iota_{V_g*})=J$. Thus $J$ is a handlebody kernel for $K$.
\end{proof}

We can now prove the implications $\textup{(b)}\Rightarrow\textup{(a)}$, $\textup{(a)}\Rightarrow\textup{(b)}$, and $\textup{(a)}\Rightarrow\textup{(c)}$ of Theorem~\ref{thm:prescribed-kernel}, leaving only $\textup{(c)}\Rightarrow\textup{(a)}$ for Sections~\ref{sec:descent} and~\ref{sec:freeness}.

\begin{proof}[Proof of $\textup{(b)}\Rightarrow\textup{(a)}$, $\textup{(a)}\Rightarrow\textup{(b)}$, and $\textup{(a)}\Rightarrow\textup{(c)}$ in Theorem~\ref{thm:prescribed-kernel}]
Assume~\textup{(b)}. Let $\langle x_1,\dots,x_u\mid r_1,\dots,r_v\rangle$ be a finite presentation of $H=\pi/J$ with $u-v=1$. Because every finite presentation $\langle X\mid R\rangle$ of $H$ satisfies $|X|-|R|\le b_1(H;\Q)=1$, the group $H$ has deficiency exactly $1$, infinite cyclic abelianization $H_{\mathrm{ab}}\cong\Z$, and finitely generated commutator subgroup $L=[H,H]$ by~\eqref{eq:commutator-kernel}. By Kochloukova's solution of the Rapaport conjecture for knot-like groups with finitely generated commutator subgroup~\cite[Corollary~2, p.~934]{Koc06}, $L$ is a free group. Lemma~\ref{lem:surface-handlebody} gives $\rk(L)\le g$, while hypothesis~\textup{(b)} gives $\rk(L)=b_1(L;\Q)\ge g$. Hence $\rk(L)=g$, and Lemma~\ref{lem:surface-handlebody} shows that $J$ is a handlebody kernel, establishing~\textup{(a)}.

Conversely, assume~\textup{(a)}, and let $Y_\Phi$ be the genus-$g$ handlebody mapping torus realizing $J=\ker(\pi_1(M)\to\pi_1(Y_\Phi))$. Since $\pi_1(V_g)\cong F_g$ on free generators $a_1,\dots,a_g$, the fundamental group $\Gamma_\Phi\coloneqq\pi_1(Y_\Phi)$ is free-by-cyclic. Choose the stable letter and base path so that it acts by $\Phi_*$. The group admits the finite presentation
\[
  \Gamma_\Phi \cong \bigl\langle a_1,\dots,a_g,t \;\big|\; t a_1 t^{-1}\Phi_*(a_1)^{-1},\dots,t a_g t^{-1}\Phi_*(a_g)^{-1}\bigr\rangle
\]
with $g+1$ generators and $g$ relators (deficiency $1$). As shown in the proof of Lemma~\ref{lem:surface-handlebody}, $\pi\to\Gamma_\Phi$ is surjective with kernel $J$, so $H=\pi/J\cong\Gamma_\Phi$. Because $H$ surjects onto $\Z$ via height and $\pi_{\mathrm{ab}}\cong\Z$ surjects onto $H_{\mathrm{ab}}$, we have $H_{\mathrm{ab}}\cong\Z$, $[H,H]\cong F_g$, and $b_1([H,H];\Q)=g$, proving~\textup{(b)}.

To deduce~\textup{(c)} from~\textup{(a)} directly, attach a four-dimensional two-handle $h^2=D^2\times D^2$ to $Y_\Phi$ along the surgery-dual circle $\gamma\subset M=\partial Y_\Phi$ (the core of the zero-surgery solid torus in $M$, isotopic to a meridian $\mu$ of $K$) with the framing that reverses zero surgery on $S^3$, producing a compact connected oriented smooth four-manifold $\mathcal{B}_\Phi=Y_\Phi\cup h^2$ with $\partial\mathcal{B}_\Phi\cong S^3$. The cocore $D_\Phi=\{0\}\times D^2\subset h^2\subset\mathcal{B}_\Phi$ is a smooth properly embedded disk with $\partial D_\Phi=K$ and exterior $\mathcal{B}_\Phi\setminus\operatorname{int}\overline{\nu}(D_\Phi)=Y_\Phi$. Because $\pi\onto\pi_1(Y_\Phi)$ is surjective and $\mu$ normally generates $\pi_1(E_K)$ and hence $\pi$, the attaching loop $\gamma$ normally generates $\pi_1(Y_\Phi)$, so $\pi_1(\mathcal{B}_\Phi)=\{1\}$. By the Wang sequence of $V_g\to Y_\Phi\to S^1$ and $H_1(Y_\Phi;\Z)\cong(\Gamma_\Phi)_{\mathrm{ab}}\cong\Z$, we have $H_*(Y_\Phi;\Z)\cong H_*(S^1;\Z)$ generated in degree one by $[\gamma]$; hence attaching $h^2$ along $\gamma$ kills $H_1$ without creating $H_2$, giving $\widetilde{H}_*(\mathcal{B}_\Phi;\Z)=0$. By Whitehead's theorem $\mathcal{B}_\Phi$ is a contractible smooth homotopy four-ball bounded by $S^3$, and $D_\Phi\subset\mathcal{B}_\Phi$ is a smooth homotopy-ribbon disk. Moreover, $\Gamma_\Phi=F_g\rtimes\Z$ is locally indicable (every nontrivial finitely generated subgroup either maps nontrivially to $\Z$ or lies in $F_g$, where it is free and nontrivial) and admits a finite classifying space of dimension at most two $B\Gamma_\Phi$ obtained as the mapping torus of a homotopy equivalence on a wedge of $g$ circles, so $\cd_{\Q}\Gamma_\Phi\le\cd_{\Z}\Gamma_\Phi\le 2$. Taking $V=\mathcal{B}_\Phi$, $D=D_\Phi$, $\Gamma=\Gamma_\Phi$, and $\rho=\operatorname{id}_{\Gamma_\Phi}$ ($\ker\rho=\{1\}$) satisfies~\eqref{eq:cond-R} with $\ker(\rho\circ i)=\ker(\pi\to\Gamma_\Phi)=J$, proving~\textup{(c)}.
\end{proof}

\begin{remark}\label{rem:enumeration-and-betti}
Condition~\textup{(b)} in Theorem~\ref{thm:prescribed-kernel} depends solely on the marked three-manifold group $\pi=\pi_1(M)$. Starting from a finite presentation of $\pi$, one may recursively enumerate candidate deficiency-one finite presentations of $H$, explicit words for the images of the generators of $\pi$, finite conjugate-product certificates verifying that the relators of $\pi$ map to $1$ and that the target generators lie in the image, and row reductions over $\Z$ and $\Q[t^{\pm 1}]$ certifying $H_{\mathrm{ab}}\cong\Z$ and $b_1([H,H];\Q)\ge g$. This yields a recursively enumerable procedure for certifying positive instances of \emph{some} handlebody kernel, without requiring a candidate four-dimensional disk as input, though it provides neither a halting criterion for nonexistence nor an algorithm to test equality with an arbitrarily specified normal subgroup $J\trianglelefteq\pi$. Separately, Agol and Ren~\cite[Corollary~1.11 and the discussion after Remark~1.12]{AR26} give an algorithm to find all predecessors for their relation on fibered knots, including a decision procedure for strong homotopy-ribbonness in a homotopy ball.
\end{remark}

\section{Homological descent and rational derived intersection}\label{sec:descent}

In this section $K\subset S^3$ is an \emph{arbitrary} oriented knot (not assumed fibered), with zero surgery $M=S^3_0(K)$ and $\pi=\pi_1(M)$. Throughout we work over $k=\Q$. For a group $\Gamma$ and $R=k[\Gamma]$, we equip $R$ with the $k$-linear anti-involution $\iota\colon R\to R$ given on group elements by $\iota(g)=g^{-1}$. Given any left (respectively right) $R$-module $X$, we denote by $\overline{X}$ the corresponding right (respectively left) $R$-module with the same underlying $k$-vector space and action $x\cdot r=\iota(r)x$ (respectively $r\cdot x=x\iota(r)$). For a left $R$-module $P$, its dual $P^*=\Hom_R(P,R)$ is a right $R$-module via $(f\cdot r)(p)=f(p)r$, and $\overline{P^*}$ is again a left $R$-module; if $P$ is finitely generated projective as a left $R$-module, then $P^*$ is finitely generated projective as a right $R$-module and $\overline{P^*}$ is finitely generated projective as a left $R$-module.

We begin by recording why the exterior boundary of any locally flat disk in a topological rational homology four-ball is canonically zero surgery $M=S^3_0(K)$.

\begin{lemma}\label{lem:zero-framing}
Let $V$ be a compact, connected, oriented topological four-manifold with $\partial V=S^3$ and $\widetilde{H}_*(V;\Q)=0$, and let $D\subset V$ be a properly embedded locally flat disk with $\partial D=K\subset S^3$. Then $D$ admits a closed normal disk bundle $\overline{\nu}(D)\cong D^2\times D^2$ meeting $\partial V$ in a closed tubular neighborhood $\overline{\nu}_{S^3}(K)$ of $K$, the compact exterior $W=V\setminus\operatorname{int}\overline{\nu}(D)$ satisfies $H_*(W;\Q)\cong H_*(S^1;\Q)$ generated in degree one by the meridian $\mu$, and the product framing, unique up to homotopy, of $\overline{\nu}(D)$ restricts on $\partial E_K$ to the Seifert zero framing, so that $\partial W$ is canonically identified with $M=S^3_0(K)$.
\end{lemma}

\begin{proof}
Use a collar of the pair $(\partial V,K)$ in $(V,D)$ to carry a normal bundle of $K$ in $S^3$ over a collar of $\partial D$. The relative results of Freedman and Quinn~\cite[9.3A, p.~137, and 9.3D, p.~147]{FQ90} extend this bundle over $D$, uniquely up to bundle isomorphism and ambient isotopy relative to a smaller collar. See also~\cite[Theorem~5.16 and proof of Theorem~5.14]{FNOP24} for the boundary case. This extends the bundle without prescribing a framing of $K$. Since $D$ is contractible, the oriented bundle is trivial and its closed disk bundle $\overline{\nu}(D)\cong D\times D^2$ meets $\partial V$ in a tubular neighborhood of $K$. Set $W=V\setminus\operatorname{int}\overline{\nu}(D)$, so that $V=W\cup_{D\times S^1}(D\times D^2)$ with $D\times S^1\simeq S^1$ generated by $\{*\}\times S^1=\mu$ and $D\times D^2\simeq\mathrm{pt}$. Because $\widetilde{H}_*(V;\Q)=0$, the rational Mayer--Vietoris sequence of this decomposition yields $H_q(W;\Q)=0$ for $q\ge 2$ and an isomorphism $H_1(D\times S^1;\Q)\xrightarrow{\cong}H_1(W;\Q)\cong\Q$ sending $[\mu]$ to a generator.

Now examine $\partial W=E_K\cup_{\partial E_K}(D\times S^1)$. On the torus $\partial E_K$, the boundary curve $\gamma=\partial(D\times\{*\})$ represents $[\lambda_K]+m[\mu]\in H_1(\partial E_K;\Z)$ for some integer $m\in\Z$, where $\lambda_K$ is the Seifert zero-framed longitude ($\lambda_K=\partial\Sigma$ in $E_K$, so $[\lambda_K]=0\in H_1(E_K;\Z)$). In the integral Mayer--Vietoris sequence for $\partial W=E_K\cup_{\partial E_K}(D\times S^1)$, the map $H_1(\partial E_K;\Z)\to H_1(E_K;\Z)\oplus H_1(D\times S^1;\Z)\cong\Z\oplus\Z$ sends $[\mu]\mapsto(1,1)$ and $[\gamma]=[\lambda_K]+m[\mu]\mapsto(m,0)$, giving $H_1(\partial W;\Z)\cong\Z/m\Z$. On the other hand, Poincar\'e--Lefschetz duality on the compact oriented four-manifold $(W,\partial W)$ over $\Q$ gives $H_2(W,\partial W;\Q)\cong H^2(W;\Q)=0$ and $H_1(W,\partial W;\Q)\cong H^3(W;\Q)=0$. The rational exact sequence of $(W,\partial W)$ therefore gives $H_1(\partial W;\Q)\cong H_1(W;\Q)\cong\Q$. Since $\dim_{\Q}((\Z/m\Z)\otimes\Q)=1$ forces $m=0$, the curve $\gamma$ is isotopic on $\partial E_K$ to $\lambda_K$, identifying $\partial W$ with $M=S^3_0(K)$ up to isotopy relative to the knot exterior.
\end{proof}

Next we include a self-contained proof of the augmentation-injectivity theorem of Gersten~\cite{Ger83} and Howie and Schneebeli~\cite{HS83}, as used in Friedl~\cite[Proposition~6.4 and proof]{Fri07} (Strebel's class~$D$~\cite{Str74}) to make completely explicit how local indicability enters both Proposition~\ref{prop:boundary-descent} and Proposition~\ref{prop:derived-intersection}. Write $\epsilon\colon k[\Gamma]\to k$ for the augmentation homomorphism $\epsilon(\sum a_g g)=\sum a_g$.

\begin{lemma}\label{lem:aug-inj}
Let $\Gamma$ be a locally indicable group and put $R=k[\Gamma]$ with $k=\Q$. Every homomorphism $\psi\colon P\to Q$ between finitely generated projective left \textup{(}or right\textup{)} $R$-modules for which the augmented map $k\otimes_R\psi\colon k\otimes_R P\to k\otimes_R Q$ \textup{(}respectively $\psi\otimes_R k$\textup{)} is injective is itself injective.
\end{lemma}

\begin{proof}
By applying the anti-involution $\overline{\,\cdot\,}$ to convert right modules into left modules while preserving $\epsilon$, it suffices to treat finitely generated projective left $R$-modules. Choose finitely generated projective left $R$-modules $P'$ and $Q'$ such that $P\oplus P'\cong R^n$ and $Q\oplus P'\oplus Q'\cong R^m$. Composing $\psi\oplus\operatorname{id}_{P'}\colon P\oplus P'\to Q\oplus P'$ with the split inclusion $Q\oplus P'\hookrightarrow Q\oplus P'\oplus Q'$ yields a left $R$-linear map $R^n\to R^m$ represented on row vectors $x=(x_1,\dots,x_n)\in R^n$ by right multiplication $x\mapsto xB$ for a matrix $B=(b_{ij})\in M_{n\times m}(R)$ whose augmented matrix $\epsilon(B)\in M_{n\times m}(k)$ has linearly independent rows over $k$.

Suppose toward a contradiction that across all locally indicable groups $\Gamma$, all integers $n,m\ge 1$, and all matrices $B\in M_{n\times m}(k[\Gamma])$ with $\rk_k\epsilon(B)=n$, there exists a nonzero vector $x\in k[\Gamma]^n\setminus\{0\}$ satisfying $xB=0$. Among all such tuples $(\Gamma,n,m,B,x)$, choose one minimizing the support excess
\begin{equation}\label{eq:excess}
  \mu(x) \coloneqq \sum_{i\,:\,x_i\neq 0}\bigl(|\supp(x_i)|-1\bigr) \ge 0.
\end{equation}
Discarding any coordinate $i$ with $x_i=0$ together with row $i$ of $B$ preserves row independence of $\epsilon(B)$ and leaves $\mu(x)$ unchanged, so we may assume $x_i\neq 0$ for every $1\le i\le n$. For each $i$, choose $g_i\in\supp(x_i)$ and replace $x_i$ by $x_i g_i^{-1}$ and row $i$ of $B$ by $g_i B_{i,\bullet}$; then $xB=0$ still holds, $1\in\supp(x_i)$ for every $i$, $|\supp(x_i)|$ is unchanged, and $\epsilon(g_i B_{i,\bullet})=\epsilon(B_{i,\bullet})$ leaves $\epsilon(B)$ unchanged.

Let $U=\langle\bigcup_{i=1}^n\supp(x_i)\rangle\le\Gamma$. Since each $\supp(x_i)$ is finite, $U$ is finitely generated, and $U$ is locally indicable as a subgroup of $\Gamma$. Choose right-coset representatives $h_1,\dots,h_s\in\Gamma$ such that $\bigcup_{i,j}\supp(b_{ij})\subseteq\bigsqcup_{\alpha=1}^s U h_\alpha$, and write $b_{ij}=\sum_{\alpha=1}^s b_{ij}^{(\alpha)}h_\alpha$ with $b_{ij}^{(\alpha)}\in k[U]$. Because $x_i\in k[U]$ and $k[\Gamma]=\bigoplus_{Uh\in U\backslash\Gamma}k[U]h$, the equation $xB=0$ is equivalent to $\sum_{i=1}^n x_i b_{ij}^{(\alpha)}=0$ in $k[U]$ for every $1\le j\le m$ and $1\le\alpha\le s$. Concatenating the blocks $B^{(\alpha)}=(b_{ij}^{(\alpha)})$ horizontally produces a matrix $B'\in M_{n\times(ms)}(k[U])$ with $xB'=0$. Any row relation $v\epsilon(B')=0$ ($v\in k^n$) sums across the $s$ blocks to $v\epsilon(B)=0$, forcing $v=0$; thus $\rk_k\epsilon(B')=n$.

If $U=\{1\}$, then $x\in k^n\setminus\{0\}$ satisfies $x\epsilon(B')=0$, contradicting $\rk_k\epsilon(B')=n$. Hence $U\neq\{1\}$, so local indicability supplies an epimorphism $\psi_U\colon U\onto\Z$. Put $K_U=\ker\psi_U\trianglelefteq U$ (again locally indicable) and choose $z\in U$ with $\psi_U(z)=1$, so $U=K_U\rtimes\langle z\rangle$. Decompose each $x_i=\sum_{d\in D_i}x_{i,d}z^d$, where $D_i=\{d\in\Z : x_{i,d}\in k[K_U]\setminus\{0\}\}$ is finite and nonempty, and write each entry $b'_{ij}$ of $B'$ as $\sum_{e\in\Z}b'_{ij,e}z^e$ with $b'_{ij,e}\in k[K_U]$. Equating the coefficient of $z^f$ ($f\in\Z$) in $\sum_{i=1}^n x_i b'_{ij}=0$ gives
\[
  \sum_{i=1}^n\sum_{d\in D_i} x_{i,d}\bigl(z^d b'_{ij,f-d}z^{-d}\bigr) = 0 \qquad \text{in }k[K_U].
\]
Let $F\subset\Z$ be the finite set of degrees $f$ for which $b'_{ij,f-d}\neq 0$ for some $1\le i\le n$, $d\in D_i$, and $1\le j\le ms$; note $F\neq\varnothing$ since $\epsilon(B')$ has no zero row. Form the nonzero vector $X=(x_{i,d})_{1\le i\le n,\,d\in D_i}$ over $k[K_U]$ and the matrix $B''$ over $k[K_U]$ with rows indexed by $\{(i,d) : d\in D_i\}$, columns indexed by $\{1,\dots,ms\}\times F$, and entries $z^d b'_{ij,f-d}z^{-d}$. Then $XB''=0$.

If $\sum_{i=1}^n\sum_{d\in D_i}c_{i,d}\epsilon(z^d b'_{ij,f-d}z^{-d})=0$ (with $c_{i,d}\in k$) holds for every pair $(j,f)\in\{1,\dots,ms\}\times F$, then it holds for all $f\in\Z$. Using $\epsilon(z^d u z^{-d})=\epsilon(u)$, multiplying by $t^f$, and summing over $f\in\Z$ gives
\[
  \sum_{i=1}^n\Bigl(\sum_{d\in D_i}c_{i,d}t^d\Bigr)\Bigl(\sum_{e\in\Z}\epsilon(b'_{ij,e})t^e\Bigr)=0\qquad\text{in }k[t^{\pm 1}]
\]
for all $1\le j\le ms$. At $t=1$ the $n\times(ms)$ matrix $(\sum_e\epsilon(b'_{ij,e})t^e)$ evaluates to $\epsilon(B')$, which has a nonzero $n\times n$ minor over $k$; that minor is therefore a nonzero Laurent polynomial in $k[t^{\pm 1}]$, so the matrix has rank $n$ over $k(t)$ and $c_{i,d}=0$ for all $(i,d)$. Thus $\epsilon(B'')$ has linearly independent rows. Finally, $1\in\supp(x_i)$ implies $0\in D_i$ for every $i$, and if $D_i=\{0\}$ held for every $i$ then $\bigcup_i\supp(x_i)\subseteq K_U$, contradicting $U\onto\Z$. Hence $|D_{i_0}|\ge 2$ for some $i_0$, and since $|\supp(x_i)|=\sum_{d\in D_i}|\supp(x_{i,d})|$, we obtain
\[
  \mu(X)=\sum_{i=1}^n\sum_{d\in D_i}\bigl(|\supp(x_{i,d})|-1\bigr)=\sum_{i=1}^n\bigl(|\supp(x_i)|-|D_i|\bigr)<\mu(x),
\]
contradicting the minimality of $\mu(x)$.
\end{proof}

We now establish homological descent from $(W,\Gamma)$ to $(M,H)$ under condition~\eqref{eq:cond-R}.

\begin{proposition}\label{prop:boundary-descent}
Let $K\subset S^3$ be an oriented knot, let $D\subset V$ be a rational-ball disk with exterior $W$ and boundary $M=S^3_0(K)$, and let $\rho\colon G=\pi_1(W)\onto\Gamma$ be an epimorphism satisfying~\eqref{eq:cond-R}. Set $H=\rho(i(\pi))\le\Gamma$, $R=k[\Gamma]$, and $A=k[H]$ \textup{(}$k=\Q$\textup{)}. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $H_{\mathrm{ab}}\cong\Z$, and the inclusion $H\hookrightarrow\Gamma$ induces isomorphisms $H_q(H;k)\xrightarrow{\cong}H_q(\Gamma;k)\cong H_q(S^1;k)$ for all $q\ge 0$;
  \item the classifying map of $\rho\circ i\colon\pi\onto H$ induces isomorphisms
  \[
    H^q(H;A)\xrightarrow{\;\cong\;}H^q(M;A)\qquad (0\le q\le 2);
  \]
  \item the trivial left $A$-module $k$ admits a resolution $0\to P_2\to P_1\to P_0\to k\to 0$ of length at most two by finitely generated projective left $A$-modules.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step~1: Splitting the exterior chain complex.}
By Kirby and Siebenmann~\cite[Essay~III, Theorem~4.1, pp.~118--119]{KS77} (see also Lurie~\cite[Lecture~34, Claim~2]{Lur14}), the compact topological manifold $W$ with boundary $M$ has the homotopy type of a finite connected CW complex $X$ of some dimension $m$. Indeed a proper homotopy inverse from a locally finite simplicial model to compact $W$ forces the model to be compact and hence finite. Let $\widetilde{W}$ and $\widetilde{X}$ be the connected regular $\Gamma$-covers corresponding to $\ker\rho$. Then $C_*(\widetilde{X};k)$ is a bounded chain complex of finitely generated free left $R$-modules computing the equivariant homology and cohomology of $\widetilde{W}$. For any local system (left $R$-module) $L$ on $W$ and any $q\ge 4$, Poincar\'e--Lefschetz duality gives $H^q(W;L)\cong H_{4-q}(W,M;L')=0$: for $q>4$ this is immediate, and for $q=4$ it holds because $W$ is connected and $M=\partial W\neq\varnothing$, so every zero-chain in $W$ is homologous along a path to $M$. If $m\ge 4$, the top differential in $\Hom_R(C_*(\widetilde{X};k),C_m)$ is $d_m^*\colon\Hom_R(C_{m-1},C_m)\to\Hom_R(C_m,C_m)$, and $H^m(W;C_m)=0$ produces $s\in\Hom_R(C_{m-1},C_m)$ with $s\circ d_m=\operatorname{id}_{C_m}$. Thus $d_m$ is split injective and $C_{m-1}=\im(d_m)\oplus\ker(s)$ with $\ker(s)$ finitely generated projective; discarding the contractible direct summand $C_m\xrightarrow{\cong}\im(d_m)$ and repeating inductively down to degree~$3$ produces a chain-homotopy equivalent complex
\[
  0\longrightarrow C_3\xrightarrow{\;d_3\;}C_2\xrightarrow{\;d_2\;}C_1\xrightarrow{\;d_1\;}C_0\longrightarrow 0
\]
of finitely generated projective left $R$-modules for $\widetilde{W}$.

Because $\pi_1(\widetilde{W})\cong\ker\rho$, the rational perfection hypothesis $H_1(\ker\rho;k)=0$ in~\eqref{eq:cond-R} gives $H_1(C)=H_1(\widetilde{W};k)=0$, while connectedness of $\widetilde{W}$ gives $H_0(C)=k$. Hence $C_2\xrightarrow{d_2}C_1\xrightarrow{d_1}C_0\to k\to 0$ is exact, and $B_1\coloneqq\ker d_1=\im d_2$ is the second syzygy of $k$ over $R$. Since $\cd_k\Gamma\le 2$ by~\eqref{eq:cond-R}, dimension shifting makes $B_1$ projective over $R$, and as a quotient of $C_2$ it is finitely generated. Splitting the surjection $d_2\colon C_2\onto B_1$ gives $C_2=Z_2\oplus B_1$ with $Z_2=\ker d_2$ finitely generated projective, and $\im d_3\subseteq Z_2$ decomposes $C_*$ as a direct sum of chain complexes:
\begin{equation}\label{eq:split-chain}
  C_* \cong \bigl(0\to B_1\hookrightarrow C_1\xrightarrow{d_1} C_0\bigr) \oplus \bigl(C_3\xrightarrow{\phi}Z_2\to 0\to 0\bigr),
\end{equation}
where $\phi=d_3\colon C_3\to Z_2$ sits in degrees $3\to 2$ and the first summand is a finite projective resolution of $k$ over $R$ whose projection from $C_*$ represents the classifying map $W\to B\Gamma$. Indeed maps from the projective chains to a resolution that lift the same augmentation are chain homotopic by successive projective lifting.

Applying $k\otimes_R -$ to~\eqref{eq:split-chain} computes $H_*(W;k)$, which equals $H_*(S^1;k)$ by Lemma~\ref{lem:zero-framing}. In degrees~$2$ and~$3$ this gives
\[
  0 = H_2(W;k) \cong H_2(\Gamma;k)\oplus\coker(k\otimes_R\phi),\qquad 0 = H_3(W;k) \cong \ker(k\otimes_R\phi),
\]
so $H_2(\Gamma;k)=0$, $H_q(\Gamma;k)=0$ for $q\ge 3$ (from the length-two resolution of $k$), $H_1(\Gamma;k)\cong H_1(W;k)\cong k$, and $k\otimes_R\phi$ is an isomorphism of finite-dimensional $k$-vector spaces. By finite projectivity of $C_3$ and $Z_2$, the augmented dual $\phi^*\otimes_R k\colon Z_2^*\otimes_R k\to C_3^*\otimes_R k$ is dual to $k\otimes_R\phi$ and is therefore also an isomorphism. Applying Lemma~\ref{lem:aug-inj} to both $\phi$ and $\phi^*$ shows that $\phi\colon C_3\to Z_2$ and $\phi^*\colon Z_2^*\to C_3^*$ are injective. Dualizing~\eqref{eq:split-chain} with $\Hom_R(-,R)$ consequently yields
\[
  H^q(\Gamma;R)\xrightarrow{\cong}H^q(W;R)\quad (0\le q\le 2),\quad H^3(W;R)\cong\coker\bigl(\phi^*\colon Z_2^*\to C_3^*\bigr),
\]
with $H^2(W;R)\cong H^2(\Gamma;R)\cong\coker(C_1^*\to B_1^*)$.

\emph{Step~2: The boundary coset defect module and part~\textup{(1)}.}
In $\widetilde{W}$, the preimage $\widetilde{M}$ of $M=\partial W$ has connected components indexed as a left $\Gamma$-set by the left cosets $\Gamma/H$, so $H_0(\widetilde{M};k)\cong k[\Gamma/H]\cong R\otimes_A k$. Define $N\coloneqq\ker(k[\Gamma/H]\xrightarrow{\epsilon} k)$. Because $H_1(\widetilde{W};k)=0$, the long exact homology sequence of $(\widetilde{W},\widetilde{M})$ over $k$ yields $H_0(W,M;R)=0$ and $H_1(W,M;R)\cong N$ as left $R$-modules. By Poincar\'e--Lefschetz duality on $(W,M)$, $\overline{N}=\overline{H_1(W,M;R)}\cong H^3(W;R)\cong\coker(\phi^*)$, giving a length-one finite projective right $R$-resolution
\begin{equation}\label{eq:N-res}
  0\longrightarrow Z_2^*\xrightarrow{\;\phi^*\;} C_3^*\longrightarrow \overline{N}\longrightarrow 0.
\end{equation}
Since $\phi^*\otimes_R k$ is an isomorphism, $\overline{N}\otimes_R k=0$ and $\Tor_q^R(\overline{N},k)=0$ for all $q\ge 0$; equivalently, $\Tor_q^R(k,N)=0$ for all $q\ge 0$. From the short exact sequence $0\to N\to R\otimes_A k\to k\to 0$ of left $R$-modules and Shapiro's lemma $\Tor_q^R(k,R\otimes_A k)\cong H_q(H;k)$ (as $R$ is free as a right $A$-module), the long exact $\Tor$ sequence proves $H_q(H;k)\xrightarrow{\cong}H_q(\Gamma;k)\cong H_q(S^1;k)$ for all $q\ge 0$. Because $H_{\mathrm{ab}}$ is a quotient of $\pi_{\mathrm{ab}}\cong\Z$ and $H_1(H;\Q)\cong\Q$, we conclude that $H_{\mathrm{ab}}\cong\Z$ generated by $\rho(i(\mu))$, establishing~\textup{(1)}.

\emph{Step~3: Relative cohomology comparison and part~\textup{(2)}.}
Let $f\colon(W,M)\to(B\Gamma,BH)$ classify $(\rho,\rho\circ i)$, using CW models and mapping cylinders to represent the pairs and choosing a cellular representative. In the universal cover $E\Gamma$ of $B\Gamma$, the preimage of $BH$ is $\bigsqcup_{gH\in\Gamma/H}EH_{gH}$, a disjoint union of contractible components indexed by $\Gamma/H$; hence $H_q(B\Gamma,BH;R)=0$ for $q\neq 1$ and $H_1(B\Gamma,BH;R)\cong N$, with $f_*\colon H_1(W,M;R)\to H_1(B\Gamma,BH;R)$ equal to $\operatorname{id}_N$ by componentwise naturality.

For $U\coloneqq H_2(W,M;R)$, Poincar\'e--Lefschetz duality gives $\overline{U}\cong H^2(W;R)\cong\coker(C_1^*\to B_1^*)$. Applying $\Hom_{\mathrm{right}\text{-}R}(-,R)$ to $C_1^*\to B_1^*\to\overline{U}\to 0$ identifies $\Hom_{\mathrm{right}\text{-}R}(\overline{U},R)$ with $\ker(B_1^{**}\to C_1^{**})\cong\ker(B_1\hookrightarrow C_1)=0$ by reflexive double duality on finitely generated projectives; via $\iota$, this gives $\Hom_R(U,R)=0$. Compare the natural universal coefficient spectral sequences $E_2^{p,q}=\Ext_R^p(H_q(-;R),R)\Rightarrow H^{p+q}(-;R)$ for $(B\Gamma,BH)$ and $(W,M)$:
\begin{itemize}
  \item Since $H_0=0$ on both pairs, $E_2^{p,0}=0$ for all $p\ge 0$, so $H^0=0$ and no differential can enter or leave $(0,1)$ or $(1,1)$.
  \item In total degree~$1$, $f^*$ induces an isomorphism $H^1(B\Gamma,BH;R)\cong\Hom_R(N,R)\xrightarrow{\cong}H^1(W,M;R)$.
  \item In total degree~$2$, $E_2^{0,2}$ vanishes on $(B\Gamma,BH)$ (since $H_2=0$) and on $(W,M)$ (since $\Hom_R(U,R)=0$), so $f^*$ induces an isomorphism $H^2(B\Gamma,BH;R)\cong\Ext_R^1(N,R)\xrightarrow{\cong}H^2(W,M;R)$.
  \item In total degree~$3$, $H^3(B\Gamma,BH;R)\cong\Ext_R^2(N,R)=0$ because~\eqref{eq:N-res} gives $\operatorname{pd}_R(N)\le 1$, while $H^3(W,M;R)\cong\overline{H_1(W;R)}=0$ by Poincar\'e--Lefschetz duality and $H_1(\widetilde{W};k)=0$.
\end{itemize}
In the long exact cohomology ladder for $f\colon(W,M)\to(B\Gamma,BH)$ with $R$-coefficients, $H^0(BH;R)=R^H=0=H^0(M;R)$ since $H$ is infinite, $H^1(BH;R)\xrightarrow{\cong}H^1(M;R)$ by the five-lemma, and in degree~$2$ the trailing terms are $H^3(B\Gamma,BH;R)=0\to 0=H^3(W,M;R)$, so the five-lemma yields $H^2(BH;R)\xrightarrow{\cong}H^2(M;R)$ without involving $H^3(B\Gamma;R)\to H^3(W;R)$. Finally, decomposing $\Gamma$ into right cosets $H\backslash\Gamma$ exhibits $A=k[H\cdot 1]$ as a left $A$-module direct summand of $R=k[\Gamma]$; by naturality for the inclusion and projection of this one summand, the isomorphism $H^q(H;R)\xrightarrow{\cong}H^q(M;R)$ restricts on that direct summand to $H^q(H;A)\xrightarrow{\cong}H^q(M;A)$ for $0\le q\le 2$, proving~\textup{(2)}.

\emph{Step~4: Finite projective resolution over $A$ and part~\textup{(3)}.}
Applying $\overline{\,\cdot\,}$ to~\eqref{eq:N-res} gives a finite projective left $R$-resolution $0\to\overline{Z_2^*}\to\overline{C_3^*}\to N\to 0$ of length~$1$, while~\eqref{eq:split-chain} gives the finite projective left $R$-resolution $0\to B_1\to C_1\to C_0\to k\to 0$ of length~$2$. By the Horseshoe Lemma applied to $0\to N\to R\otimes_A k\to k\to 0$, the induced module $R\otimes_A k$ admits a resolution
\[
  0\longrightarrow Q_2\longrightarrow Q_1\longrightarrow Q_0\longrightarrow R\otimes_A k\longrightarrow 0
\]
of length~$2$ by finitely generated projective left $R$-modules. Because $H=\rho(i(\pi))$ is finitely generated and $\cd_k H\le\cd_k\Gamma\le 2$, we may choose an exact sequence $0\to P_2\to P_1\to P_0\to k\to 0$ of left $A$-modules with $P_0,P_1$ finitely generated free and $P_2$ projective. As a right $A$-module, $R=\bigoplus_{gH\in\Gamma/H}gA$ is free with $1\cdot A$ as a direct summand. Tensoring $P_*$ on the left with $R\otimes_A -$ preserves exactness, producing a second projective left $R$-resolution of $R\otimes_A k$. Generalized Schanuel's lemma (applying Schanuel's lemma twice) yields an isomorphism of left $R$-modules
\begin{equation}\label{eq:schanuel}
  (R\otimes_A P_2)\oplus Q_1\oplus(R\otimes_A P_0) \;\cong\; Q_2\oplus(R\otimes_A P_1)\oplus Q_0.
\end{equation}
Every term on the right-hand side of~\eqref{eq:schanuel} is finitely generated over $R$, so the direct summand $R\otimes_A P_2$ is finitely generated over $R$. Writing a finite $R$-generating set of $R\otimes_A P_2$ in terms of finitely many pure tensors $r_\nu\otimes p_\nu$ and setting $P'_2=\sum_\nu Ap_\nu\subseteq P_2$, right exactness of $R\otimes_A -$ gives $R\otimes_A(P_2/P'_2)=0$. Since $1\cdot A$ is a right $A$-module direct summand of $R$, $P_2/P'_2$ embeds in $R\otimes_A(P_2/P'_2)=0$, so $P_2=P'_2$ is finitely generated over $A$. This proves~\textup{(3)}.
\end{proof}

We now deduce part~\textup{(1)} of Theorem~\ref{thm:intrinsic-kernel} for an arbitrary knot $K\subset S^3$.

\begin{proposition}\leavevmode\label{prop:derived-intersection}
Under the hypotheses and notation of Proposition~\ref{prop:boundary-descent}, Harvey's rational derived series~\eqref{eq:rational-derived} satisfies
\[
  H\cap D_n\Gamma=D_n H\qquad\text{and}\qquad \rho^{-1}(D_n\Gamma)=D_n G
\]
for every integer $n\ge 0$. Consequently $(\rho\circ i)^{-1}(D_n H)=i^{-1}(D_n G)$ for all $n\ge 0$ and $(\rho\circ i)^{-1}(D_\omega H)=i^{-1}(D_\omega G)$.
\end{proposition}

\begin{proof}
Fix $n\ge 0$ and put $Q_n=\Gamma/D_n\Gamma$, with quotient projection $\pi_n\colon\Gamma\onto Q_n$, and view $V_n=k[Q_n]$ as a right $R$-module via $\pi_n$. By definition~\eqref{eq:rational-derived}, each successive quotient $D_m\Gamma/D_{m+1}\Gamma\hookrightarrow H_1(D_m\Gamma;\Q)$ ($0\le m<n$) is torsion-free abelian, so $Q_n$ is poly-torsion-free-abelian and therefore locally indicable~\cite[Lemma~3.5 and Corollary~3.6]{Har05} (for any nontrivial finitely generated subgroup $U\le Q_n$, the largest $m<n$ with $U\le D_m\Gamma/D_n\Gamma$ maps $U$ onto a nontrivial finitely generated subgroup of $D_m\Gamma/D_{m+1}\Gamma$, which is free abelian of positive rank).

Applying $V_n\otimes_R -$ to the length-one finite projective left $R$-resolution $0\to\overline{Z_2^*}\xrightarrow{\overline{\phi^*}}\overline{C_3^*}\to N\to 0$ obtained from~\eqref{eq:N-res} yields a homomorphism $\operatorname{id}_{V_n}\otimes_R\overline{\phi^*}\colon V_n\otimes_R\overline{Z_2^*}\to V_n\otimes_R\overline{C_3^*}$ of finitely generated projective left $k[Q_n]$-modules. Because the augmentation $R\to k$ factors through $k[Q_n]\to k$, applying $k\otimes_{k[Q_n]}-$ recovers $k\otimes_R\overline{\phi^*}$, which is an isomorphism. Lemma~\ref{lem:aug-inj}, applied over the locally indicable group ring $k[Q_n]$, implies that $\operatorname{id}_{V_n}\otimes_R\overline{\phi^*}$ is injective. Hence $\Tor_1^R(V_n,N)=0$.

From the $\Tor$ exact sequence of $0\to N\to R\otimes_A k\to k\to 0$ and Shapiro's lemma ($\Tor_1^R(V_n,R\otimes_A k)\cong\Tor_1^A(V_n|_A,k)=H_1(H;V_n)$ since $R$ is free as a right $A$-module), we obtain an injection $H_1(H;V_n)\hookrightarrow H_1(\Gamma;V_n)$. Over $\Gamma$, $V_n=k[\Gamma/D_n\Gamma]\cong k\otimes_{k[D_n\Gamma]}R$, so Shapiro's lemma identifies $H_1(\Gamma;V_n)\cong H_1(D_n\Gamma;k)$. Over $H$, right multiplication by $\pi_n(H)\le Q_n$ decomposes $V_n|_A=\bigoplus_{q\in Q_n/\pi_n(H)}k[q\cdot\pi_n(H)]$, where the identity-coset summand ($q=1$) has stabilizer $\{h\in H : \pi_n(h)=1\}=H\cap D_n\Gamma$ and is therefore isomorphic to $k\otimes_{k[H\cap D_n\Gamma]}A$. Naturality of Shapiro's lemma identifies the restriction of $H_1(H;V_n)\hookrightarrow H_1(\Gamma;V_n)$ to that direct summand with the canonical homomorphism
\begin{equation}\label{eq:shapiro-identity}
  H_1(H\cap D_n\Gamma;\Q)\;\hookrightarrow\; H_1(D_n\Gamma;\Q),
\end{equation}
proving that~\eqref{eq:shapiro-identity} is injective for every $n\ge 0$. We prove $H\cap D_n\Gamma=D_n H$ by induction on $n$: for $n=0$ both sides equal $H$, and if $H\cap D_n\Gamma=D_n H$, injectivity of~\eqref{eq:shapiro-identity} ensures that an element of $D_n H=H\cap D_n\Gamma$ maps to zero in $H_1(D_n H;\Q)$ if and only if it maps to zero in $H_1(D_n\Gamma;\Q)$, giving $D_{n+1}H=H\cap D_{n+1}\Gamma$.

Similarly, put $P=\ker\rho$. We prove $\rho^{-1}(D_n\Gamma)=D_n G$ by induction on $n$. For $n=0$ both equal $G$. Assuming $\rho^{-1}(D_n\Gamma)=D_n G$, note that $P\subseteq\rho^{-1}(D_n\Gamma)=D_n G$ and $\rho(D_n G)=D_n\Gamma$ (by surjectivity of $\rho$), giving a short exact sequence $1\to P\to D_n G\to D_n\Gamma\to 1$. Because $H_1(P;\Q)=0$, the rational homology five-term exact sequence $H_1(P;\Q)_{D_n\Gamma}\to H_1(D_n G;\Q)\to H_1(D_n\Gamma;\Q)\to 0$ yields an isomorphism $H_1(D_n G;\Q)\xrightarrow{\cong}H_1(D_n\Gamma;\Q)$, whence $\rho^{-1}(D_{n+1}\Gamma)=D_{n+1}G$. Taking preimages under $i\colon\pi\to G$ (using $\rho(i(\pi))=H$) gives $(\rho\circ i)^{-1}(D_n H)=(\rho\circ i)^{-1}(H\cap D_n\Gamma)=i^{-1}(\rho^{-1}(D_n\Gamma))=i^{-1}(D_n G)$ for all $n\ge 0$, and intersecting over $n\ge 0$ gives $(\rho\circ i)^{-1}(D_\omega H)=i^{-1}(D_\omega G)$.
\end{proof}

\begin{remark}\label{rem:harvey-series}
Harvey's rational derived series~\eqref{eq:rational-derived} uses torsion in abelian groups. The torsion-free derived series in Cochran and Harvey~\cite[Section~2]{CH05} instead uses module torsion. We use the former throughout. Proposition~\ref{prop:derived-intersection} needs the injection~\eqref{eq:shapiro-identity} at each stage. A rational homology isomorphism of groups need not induce an injection at the next stage. For example, abelianization of the trefoil group induces such an isomorphism since its classifying space is its fibered knot exterior, yet it kills the rank-two first homology of the commutator subgroup.
\end{remark}

\section{Commutator freeness, fiber rank, and positive deficiency}\label{sec:freeness}

Return now to a fibered knot $K\subset S^3$ of genus $g\ge 0$ with zero surgery $M=S^3_0(K)$, $\pi=\pi_1(M)$, and closed fiber $\Sigma_g$. Suppose first that $D\subset V$ and $\rho\colon G\onto\Gamma$ satisfy~\eqref{eq:cond-R} with $\ker(\rho\circ i)=J$, so that $H=\rho(i(\pi))\cong\pi/J$ satisfies the conclusions of Proposition~\ref{prop:boundary-descent}. In particular $H_{\mathrm{ab}}\cong\Z$, so as in Section~\ref{sec:presentation} we have $H=L\rtimes_\alpha\langle t\rangle$ where $t=\rho(i(\mu))$, $\chi\colon H\onto\Z$ sends $t\mapsto 1$, and $L=\ker\chi=[H,H]$ is finitely generated. Let $0\to P_2\xrightarrow{d_2}P_1\xrightarrow{d_1}P_0\to k\to 0$ ($k=\Q$, $A=k[H]$) be the resolution of $k$ by finitely generated projective left $A$-modules furnished by Proposition~\ref{prop:boundary-descent}(3).

\begin{lemma}\label{lem:commutator-free}
Under condition~\eqref{eq:cond-R} for a fibered knot $K$, the commutator subgroup $L=[H,H]$ is a free group of finite rank.
\end{lemma}

\begin{proof}
Let $S_+$ and $S_-$ denote the two skew Laurent series rings over $k[L]$ with twisting $tc=\alpha(c)t$ ($c\in k[L]$), consisting of formal series $\sum_{n\in\Z}c_n t^n$ ($c_n\in k[L]$) whose support in $n$ is bounded below (for $S_+$) or bounded above (for $S_-$). We work with each $S\in\{S_+,S_-\}$ separately, making no flatness assumption on $S$ over $A$.

First we show that $H_0(S\otimes_A P_*)=H_1(S\otimes_A P_*)=0$. Present $H=L\rtimes_\alpha\langle t\rangle$ on generators $t,y_1,\dots,y_m$ ($m\ge 0$, where $y_1,\dots,y_m$ generate $L$) with relators consisting of all words in $\{y_1^{\pm 1},\dots,y_m^{\pm 1}\}$ trivial in $L$ together with $u_{i,\delta}=t^\delta y_i t^{-\delta}w_{i,\delta}(y)^{-1}$ for $1\le i\le m$ and both signs $\delta\in\{+1,-1\}$, where $w_{i,\delta}(y)$ represents $\alpha^\delta(y_i)\in L$. Adjoining cells of dimension at least three to the universal cover of this presentation two-complex produces a free left $A$-resolution $F_*=(\cdots\to F_3\to F_2\xrightarrow{\partial_2}F_1\xrightarrow{\partial_1}F_0)\to k\to 0$ with $F_0=A$ and $F_1=Ae_t\oplus\bigoplus_{j=1}^m Ae_{y_j}$, where $\partial_1(e_t)=t-1$ and $\partial_1(e_{y_j})=y_j-1$. Because $P_*$ and $F_*$ are both projective left $A$-resolutions of $k$, they are chain homotopy equivalent over $A$, so $H_q(S\otimes_A P_*)\cong H_q(S\otimes_A F_*)$ for all $q$.

In $S_+$, $(t-1)^{-1}=-\sum_{n=0}^\infty t^n$, while in $S_-$, $(t-1)^{-1}=\sum_{n=1}^\infty t^{-n}$; thus $t-1$ is a two-sided unit in $S$. Consequently $\tilde{\partial}_1=\operatorname{id}_S\otimes_A\partial_1\colon Se_t\oplus S^m\to S$ is surjective (giving $H_0(S\otimes_A F_*)=0$), and $(f_t,f_1,\dots,f_m)\in\ker\tilde{\partial}_1$ holds if and only if $f_t=-(\sum_{j=1}^m f_j(y_j-1))(t-1)^{-1}$. Projection to the $y$-coordinates therefore defines an $S$-module isomorphism $\operatorname{pr}_y\colon\ker\tilde{\partial}_1\xrightarrow{\cong}S^m$ (trivial when $m=0$). Evaluating left Fox derivatives in $A$ using $t^\delta y_i t^{-\delta}w_{i,\delta}^{-1}=1$ in $H$ gives
\begin{equation}\label{eq:fox-row}
  \operatorname{pr}_y\bigl(\tilde{\partial}_2(e_{u_{i,\delta}})\bigr) = \Bigl(t^\delta\delta_{ij}-\frac{\partial w_{i,\delta}}{\partial y_j}\Bigr)_{j=1}^m,
\end{equation}
so the $m$ relators $u_{1,\delta},\dots,u_{m,\delta}$ contribute the row matrix $t^\delta I_m-B_\delta$ with $B_\delta=(\partial w_{i,\delta}/\partial y_j)\in M_m(k[L])$. For $S=S_+$ choose $\delta=-1$: we have $t^{-1}I_m-B_-=t^{-1}(I_m-tB_-)$, and since $(tB_-)^n=\alpha(B_-)\alpha^2(B_-)\cdots\alpha^n(B_-)t^n$ has pure $t$-degree $+n$, the geometric series $\sum_{n=0}^\infty(tB_-)^n$ converges formally in $M_m(S_+)$, making $t^{-1}I_m-B_-$ invertible over $S_+$. For $S=S_-$ choose $\delta=+1$: $tI_m-B_+=t(I_m-t^{-1}B_+)$ is likewise invertible over $S_-$ via $\sum_{n=0}^\infty(t^{-1}B_+)^n$. In both cases $\operatorname{pr}_y\circ\tilde{\partial}_2$ is surjective onto $S^m$, so $H_1(S\otimes_A P_*)\cong H_1(S\otimes_A F_*)=0$.

Next we prove $Q_\pm\coloneqq H_2(S_\pm\otimes_A P_*)=0$. In $0\to S_\pm\otimes_A P_2\xrightarrow{\tilde{d}_2}S_\pm\otimes_A P_1\xrightarrow{\tilde{d}_1}S_\pm\otimes_A P_0\to 0$, surjectivity of $\tilde{d}_1$ onto the projective module $S_\pm\otimes_A P_0$ gives $S_\pm\otimes_A P_1\cong Z_{1,\pm}\oplus(S_\pm\otimes_A P_0)$ with $Z_{1,\pm}=\ker\tilde{d}_1$ finitely generated projective, and $H_1=0$ means $\tilde{d}_2$ surjects onto $Z_{1,\pm}$, giving $(S_\pm\otimes_A P_2)\oplus(S_\pm\otimes_A P_0)\cong Q_\pm\oplus(S_\pm\otimes_A P_1)$. Two rank facts force $Q_\pm=0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Because $H\le\Gamma$ is locally indicable, $H$ is torsion-free, and $\cd_{\Q}H\le 2$ by restriction. By Eckmann's theorem on the Bass conjecture for groups of rational cohomological dimension at most two~\cite[Sections~0.1(d) and~3.2]{Eck86} (see also Chatterji and Mislin~\cite[Section~1]{CM09}), for each finitely generated projective $A$-module $P_i$, every nonidentity conjugacy-class sum in the Hattori--Stallings trace of an idempotent matrix representing $P_i$ vanishes. Hence its identity-coefficient trace---equal to the von Neumann dimension $\dim_{\mathcal{N}(H)}(\mathcal{N}(H)\otimes_A P_i)$---coincides with its augmented trace $\dim_k(k\otimes_A P_i)$. By Proposition~\ref{prop:boundary-descent}(1), $\sum_{i=0}^2(-1)^i\dim_k(k\otimes_A P_i)=\chi(H;k)=1-1+0=0$, so $\sum_{i=0}^2(-1)^i\dim_{\mathcal{N}(H)}(\mathcal{N}(H)\otimes_A P_i)=0$.
  \item By Jaikin-Zapirain and L\'opez-\'Alvarez~\cite[Corollaries~6.2 and~6.3]{JL20}, for the locally indicable group $H$ the division closure $\mathcal{D}_H$ of $A=k[H]$ inside the $\ast$-regular ring $\mathcal{U}(H)$ of affiliated operators of $\mathcal{N}(H)$ is a Hughes-free division ring. The von Neumann Sylvester rank restricted to this division ring equals its matrix rank, as one sees by diagonal reduction. Let $\mathcal{D}_L\subseteq\mathcal{D}_H$ be the division closure of $k[L]$. Hughes-freeness guarantees left $\mathcal{D}_L$-linear independence of $\{t^n\}_{n\in\Z}$, so the skew Laurent polynomial ring $\mathcal{D}_L[t^{\pm 1};\alpha]$ embeds in $\mathcal{D}_H$; its Ore skew field of fractions $\mathcal{D}_L(t;\alpha)$ lies in $\mathcal{D}_H$ and contains $k[H]$, whence $\mathcal{D}_H=\mathcal{D}_L(t;\alpha)$. Both $\mathcal{D}_H$ and $S_\pm$ embed as $A$-algebras into the skew Laurent series division ring $\mathcal{E}_\pm=\mathcal{D}_L((t^{\pm 1};\alpha^{\pm1}))$.
\end{enumerate}
Extending $(S_\pm\otimes_A P_2)\oplus(S_\pm\otimes_A P_0)\cong Q_\pm\oplus(S_\pm\otimes_A P_1)$ along $S_\pm\hookrightarrow\mathcal{E}_\pm$ gives
\[
  \dim_{\mathcal{E}_\pm}(\mathcal{E}_\pm\otimes_{S_\pm}Q_\pm) = \sum_{i=0}^2(-1)^i\dim_{\mathcal{D}_H}(\mathcal{D}_H\otimes_A P_i) = 0.
\]
Thus any idempotent matrix over $S_\pm$ presenting $Q_\pm$ maps to zero over $\mathcal{E}_\pm$; by injectivity of $S_\pm\hookrightarrow\mathcal{E}_\pm$, that idempotent is already zero over $S_\pm$, so $Q_\pm=0$ and $\tilde{d}_2\colon S_\pm\otimes_A P_2\to S_\pm\otimes_A P_1$ admits a left $S_\pm$-linear retraction $s_\pm\colon S_\pm\otimes_A P_1\to S_\pm\otimes_A P_2$.

Choose an $A$-linear split embedding $j\colon P_2\hookrightarrow A^N$ with $A$-linear retraction $q\colon A^N\onto P_2$ ($q\circ j=\operatorname{id}_{P_2}$), and write $j_\pm=\operatorname{id}_{S_\pm}\otimes_A j\colon S_\pm\otimes_A P_2\hookrightarrow S_\pm^N$. On $S_+^N$ and $S_-^N$, the truncations $\pi_{<0}(\sum_{n\in\Z}c_n t^n)=\sum_{n<0}c_n t^n$ and $\pi_{\ge 0}(\sum_{n\in\Z}c_n t^n)=\sum_{n\ge 0}c_n t^n$ have finitely many nonzero terms, land in $A^N=(\bigoplus_{n\in\Z}k[L]t^n)^N$, and are left $k[L]$-linear. Define $s\colon P_1\to P_2$ by
\begin{equation}\label{eq:two-truncations}
  s(v) \coloneqq q\Bigl(\pi_{<0}\bigl(j_+(s_+(1\otimes v))\bigr)+\pi_{\ge 0}\bigl(j_-(s_-(1\otimes v))\bigr)\Bigr)\qquad (v\in P_1).
\end{equation}
Then $s$ is left $k[L]$-linear, and for $v=d_2(p)$ ($p\in P_2$) we have $j_\pm(s_\pm(1\otimes d_2(p)))=j(p)\in A^N$, so $\pi_{<0}(j(p))+\pi_{\ge 0}(j(p))=j(p)$ and $s(d_2(p))=q(j(p))=p$. Hence $d_2\colon P_2\to P_1$ splits over $k[L]$. Because $A$ is free as a left $k[L]$-module, $P_0$ and $P_1$ are projective over $k[L]$, and $\im(d_1)\cong P_1/d_2(P_2)$ is a direct summand of $P_1$ over $k[L]$, hence projective over $k[L]$. The exact sequence $0\to\im(d_1)\to P_0\to k\to 0$ therefore shows $\cd_{\Q}L\le 1$ (compare Fisher~\cite[Theorem~4.7]{Fis25}). Since $L\le H$ is torsion-free, the torsion-free form of Swan's theorem~\cite{Swa69}, as stated in~\cite[Section~1, immediately before Theorem~A]{CMW25}, implies that $L$ is free, of finite rank because $L$ is finitely generated.
\end{proof}

\begin{remark}\label{rem:weighted-novikov}
One can also prove $Q_\pm=0$ in Lemma~\ref{lem:commutator-free} without invoking affiliated-operator division rings, following the weighted Novikov trace method of Sikorav~\cite[Section~1.6, pp.~8--10]{Sik17}. For each sign $\varepsilon\in\{+1,-1\}$, intersect $S_\varepsilon$ ($S_{+1}=S_+$, $S_{-1}=S_-$) with the weighted subring
\[
  S_{\varepsilon,r}=\Bigl\{\sum_{h\in H}a_h h\in S_\varepsilon \;:\; \sum_{h\in H}|a_h|\,r^{\varepsilon\chi(h)}<\infty\Bigr\}
\]
for $0<r<1$ chosen small enough that $(t-1)^{-1}$ and the geometric inverse of $I_m-t^{\varepsilon}B_{-\varepsilon}$ converge in weighted $\ell^1$-norm inside $M_m(S_{\varepsilon,r})$. The projection to the fiber coordinates and the splittings through degree one therefore work over this subring itself. In particular its remaining degree-two homology is a finite projective summand with trace the alternating sum of the traces of the three terms. Rescaling group elements by $h\mapsto r^{\varepsilon\chi(h)}h$ embeds $S_{\varepsilon,r}$ injectively into $\ell^1(H)\subseteq\mathcal{N}(H)$ while preserving the identity coefficient of every element. By Eckmann's trace theorem~\cite[Sections~0.1(d) and~3.2]{Eck86} and $\chi(H;\Q)=0$, an idempotent matrix $e$ over $S_{\varepsilon,r}$ presenting $H_2(S_{\varepsilon,r}\otimes_A P_*)$ maps to an idempotent operator $\tilde{e}$ over $\mathcal{N}(H)$ of von Neumann trace $\tau(\tilde{e})=0$. Letting $p$ be the orthogonal projection onto the closed range of $\tilde{e}$, we have $\tilde{e}p=p$ and $p\tilde{e}=\tilde{e}$, so cyclicity and faithfulness of $\tau$ give $\tau(p)=\tau(\tilde{e}p)=\tau(p\tilde{e})=\tau(\tilde{e})=0$, whence $p=0$ and $\tilde{e}=0$. Injectivity of $S_{\varepsilon,r}\hookrightarrow\ell^1(H)$ gives $e=0$, and the truncation formula~\eqref{eq:two-truncations} proceeds identically.
\end{remark}

We next determine the exact rank of $L$ via the cochain mapping cone of Proposition~\ref{prop:boundary-descent}(2), completing both Theorem~\ref{thm:prescribed-kernel} and Theorem~\ref{thm:intrinsic-kernel}.

\begin{lemma}\label{lem:cone-rank}
In the setting of Lemma~\ref{lem:commutator-free}, the free group $L=[H,H]$ has rank $\rk(L)=g$.
\end{lemma}

\begin{proof}
Let $C_*(M;A)$ be the cellular chain complex of the connected $H$-cover of the closed oriented three-manifold $M$ with respect to a finite CW triangulation of $M$, so that $C^*(M;A)=\Hom_A(C_*(M;A),A)$ is concentrated in cochain degrees $0,1,2,3$ and consists of finitely generated free right $A$-modules. Let $P^*=\Hom_A(P_*,A)$ ($0\to P^0\to P^1\to P^2\to 0$ in degrees $0,1,2$) be the dual of the resolution from Proposition~\ref{prop:boundary-descent}(3), and let $f^*\colon P^*\to C^*(M;A)$ be a cochain map representing the comparison $H^*(H;A)\to H^*(M;A)$. Form the mapping cone cochain complex $D^*$ with
\[
  D^i = C^i(M;A)\oplus P^{i+1},\qquad \delta_D^i(c,p)=\bigl(\delta_M^i(c)+f^{i+1}(p),\,-\delta_P^{i+1}(p)\bigr),
\]
which is nonzero in the five degrees $i\in\{-1,0,1,2,3\}$ (specifically $D^{-1}=P^0$, $D^0=C^0(M;A)\oplus P^1$, $D^1=C^1(M;A)\oplus P^2$, $D^2=C^2(M;A)$, and $D^3=C^3(M;A)$). By Proposition~\ref{prop:boundary-descent}(2), $f^*\colon H^q(P^*)\to H^q(M;A)$ is an isomorphism for $q=0,1,2$, while $P^q=0$ for $q<0$ and $q\ge 3$; the mapping-cone long exact sequence therefore gives $H^i(D^*)=0$ for $i=-1,0,1,2$ and $H^3(D^*)\cong H^3(M;A)$. By three-dimensional Poincar\'e duality on $M$ and connectedness of the $H$-cover ($\pi\onto H$ is surjective), $H^3(M;A)\cong\overline{H_0(M;A)}\cong k$ as a right $A$-module. Reading $D^*$ backwards by setting $E_j=D^{3-j}$ ($0\le j\le 4$) thus produces a length-four resolution
\[
  0\longrightarrow D^{-1}\longrightarrow D^0\longrightarrow D^1\longrightarrow D^2\longrightarrow D^3\longrightarrow k\longrightarrow 0
\]
of the trivial right $A$-module $k$ by finitely generated projective right $A$-modules.

View $\Lambda=k[t^{\pm 1}]=k[H/L]\cong A\otimes_{k[L]}k$ as a left $A$-module via $\chi$. Tensoring $E_*$ on the right with $-\otimes_A\Lambda$ and applying Shapiro's lemma ($A$ is free as a right $k[L]$-module) gives
\[
  H^i(D^*\otimes_A\Lambda) = \Tor_{3-i}^A(k,A\otimes_{k[L]}k) \cong \Tor_{3-i}^{k[L]}(k,k) = H_{3-i}(L;k).
\]
Because each $P_q$ and $C_q(M;A)$ is finitely generated projective over $A$, the natural evaluation map $\Hom_A(-,A)\otimes_A\Lambda\to\Hom_A(-,\Lambda)$ is an isomorphism, identifying $D^*\otimes_A\Lambda$ with the mapping cone of $H^*(H;\Lambda)\to H^*(M;\Lambda)$ at cochain level. Since $L\cong F_r$ is free (where $r=\rk(L)$), $H_2(L;k)=0$, while $P^3=0$ gives $H^3(H;\Lambda)=0$. In degree $i=2$ the mapping-cone exact sequence therefore reduces to
\begin{equation}\label{eq:cone-ses}
  0\longrightarrow H^2(H;\Lambda)\longrightarrow H^2(M;\Lambda)\longrightarrow H_1(L;k)\longrightarrow 0.
\end{equation}
Using the adjunction $\Hom_A(-,\Lambda)\cong\Hom_\Lambda(\Lambda\otimes_A -,\Lambda)$ and universal coefficients over the PID $\Lambda=k[t^{\pm 1}]$, we have $H^2(H;\Lambda)\cong\Ext_\Lambda^1(H_1(L;k),\Lambda)$ since $H_2(L;k)=0$. Because $H_1(L;k)\cong k^r$ is a finite-dimensional torsion $\Lambda$-module, decomposing it into cyclic $\Lambda$-summands gives
\[
  \dim_k H^2(H;\Lambda)=\dim_k\Ext_\Lambda^1(H_1(L;k),\Lambda)=\dim_k H_1(L;k)=r.
\] Likewise, on the infinite cyclic cover $M_\infty\simeq\Sigma_g$ of $M$, $H_2(M_\infty;k)\cong\Lambda/(t-1)$ is torsion over $\Lambda$ so $\Hom_\Lambda(H_2(M_\infty;k),\Lambda)=0$, giving $H^2(M;\Lambda)\cong\Ext_\Lambda^1(H_1(\Sigma_g;k),\Lambda)$ of $k$-dimension $2g$ for every $g\ge 0$. Counting $k$-dimensions in~\eqref{eq:cone-ses} yields $r+r=2g$, so $r=g$.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:prescribed-kernel} and~\ref{thm:intrinsic-kernel}]
In Theorem~\ref{thm:prescribed-kernel}, suppose~\textup{(c)} holds with $\ker(\rho\circ i)=J$. By Proposition~\ref{prop:boundary-descent}(1), $H=\rho(i(\pi))\cong\pi/J$ satisfies $H_{\mathrm{ab}}\cong\Z$. By Lemmas~\ref{lem:commutator-free} and~\ref{lem:cone-rank}, $L=[H,H]$ is free of rank $g$, so Lemma~\ref{lem:surface-handlebody} proves that $J$ is a handlebody kernel, establishing~\textup{(a)}. Together with Section~\ref{sec:presentation}, this proves $\textup{(a)}\Leftrightarrow\textup{(b)}\Leftrightarrow\textup{(c)}$ and $[H,H]\cong F_g$; the final equivalence with bounding a smooth homotopy-ribbon disk in a smooth homotopy four-ball is Casson--Gordon~\cite[Theorem~5.1]{CG83} in the form of Miller--Zupan~\cite[Section~2.3, Theorem~2.5]{MZ23}.

In Theorem~\ref{thm:intrinsic-kernel}, part~\textup{(1)} was proved in Proposition~\ref{prop:derived-intersection}. When $K$ is fibered, Lemma~\ref{lem:commutator-free} and $H/L\cong\Z$ give $D_1 H=L\cong F_g$. Because every subgroup of a free group is free and hence has torsion-free abelianization, induction on $m\ge 0$ shows that $D_{m+1}H=L^{(m)}$ agrees with the ordinary derived series of $L\cong F_g$. For completeness, use the Magnus expansion~\cite{Mag35} sending each free generator $x_j$ to $1+X_j$ in the noncommutative integral power series ring. A nonempty reduced syllable word $x_{i_1}^{e_1}\cdots x_{i_s}^{e_s}$ has coefficient $\prod_j e_j\ne0$ on $X_{i_1}\cdots X_{i_s}$, since consecutive indices differ and each factor must supply one letter. The expansion is injective. Commutators of units equal to $1$ modulo degrees $a$ and $b$ respectively are $1$ modulo degree $a+b$, by multiplying in the truncated ring. Thus the $m$-th derived group is $1$ modulo degree $2^m$ and $\bigcap_{m\ge 0}L^{(m)}=\{1\}$, so $D_\omega H=\{1\}$. Applying part~\textup{(1)} yields $\ker(\rho\circ i)=(\rho\circ i)^{-1}(D_\omega H)=i^{-1}(D_\omega G)$, proving Theorem~\ref{thm:intrinsic-kernel}(2).
\end{proof}

We now prove the cyclic-cover rank inequality for an arbitrary rational-ball disk without~\eqref{eq:cond-R} (compare Cha~\cite[Theorem~5.13]{Cha07} on rational concordance complexity and Alexander kernels) and deduce Theorem~\ref{thm:positive-deficiency}.

\begin{lemma}\label{lem:cyclic-cover-rank}
Let $K\subset S^3$ be a fibered knot of genus $g\ge 0$, and let $D\subset V$ be any rational-ball disk for $K$ with exterior $W$, group $G=\pi_1(W)$, and boundary homomorphism $i\colon\pi\to G$. Let $\psi\colon G\onto\Z$ be the unique epimorphism with $\ker\psi=D_1 G$ and $d\coloneqq\psi(i(\mu))>0$, and let $W_\infty\to W$ be the connected infinite cyclic cover corresponding to $\ker\psi$, with base boundary component $M_{\infty,0}\simeq\Sigma_g$. Then
\[
  \dim_{\Q}\im\bigl(H_1(M_{\infty,0};\Q)\longrightarrow H_1(W_\infty;\Q)\bigr) \;\ge\; g.
\]
\end{lemma}

\begin{proof}
Because $W$ has finite CW homotopy type and $H_1(G;\Q)\cong H_1(W;\Q)\cong\Q$ is generated by $i_*[\mu]$ (Lemma~\ref{lem:zero-framing}), $G/D_1 G\cong\Z$, so $\psi\colon G\onto\Z$ is well-defined with $d=\psi(i(\mu))\ge 1$ and $\psi\circ i=d\cdot\chi_M$. Let $\tau$ generate the deck group of $W_\infty\to W$ and set $\Lambda=\Q[\tau^{\pm 1}]$. Since $\psi(i(\pi))=d\Z$ has index $d$ in $\Z$ and $\ker(\psi\circ i)=\ker\chi_M=\pi_1(\Sigma_g)$, the boundary $\partial W_\infty$ decomposes into $d$ connected components $\bigsqcup_{j=0}^{d-1}\tau^j M_{\infty,0}$ permuted transitively by $\tau$, each homotopy equivalent to the infinite cyclic cover $M_\infty\simeq\Sigma_g$ of $M$.

Each $H_q(W_\infty;\Q)$ is a finitely generated $\Lambda$-module. In the Milnor--Wang exact sequence
\[
  0\to H_q(W_\infty;\Q)/(\tau-1)\to H_q(W;\Q)\to H_{q-1}(W_\infty;\Q)^{\tau=1}\to 0,
\]
for $q=1$ the right-hand surjection $H_1(W;\Q)\onto H_0(W_\infty;\Q)^{\tau=1}$ maps $\Q$ onto $\Q$ and is therefore an isomorphism, while for $q\ge 2$ we have $H_q(W;\Q)=0$. Hence $H_q(W_\infty;\Q)/(\tau-1)=0$ for every $q\ge 1$. Over the PID $\Lambda$, each $H_q(W_\infty;\Q)$ ($q\ge 1$) is thus a finitely generated torsion $\Lambda$-module of finite dimension $a_q\coloneqq\dim_{\Q}H_q(W_\infty;\Q)$ over $\Q$, and $H_0(W_\infty;\Q)\cong\Lambda/(\tau-1)$ is also torsion of dimension $a_0=1$.

By Poincar\'e--Lefschetz duality on $(W,M)$ with $\Lambda$-coefficients and universal coefficients over the PID $\Lambda$, we have $\Hom_\Lambda(H_{4-j}(W_\infty;\Q),\Lambda)=0$ for every $0\le j\le 3$, which gives
\[
  \dim_{\Q}H_j(W_\infty,\partial W_\infty;\Q) = \dim_{\Q}\Ext_\Lambda^1\bigl(H_{3-j}(W_\infty;\Q),\Lambda\bigr) = a_{3-j}.
\]
Connectedness of $W_\infty$ and $\partial W_\infty\neq\varnothing$ imply $H_0(W_\infty,\partial W_\infty;\Q)=0$, so $a_3=0$. Writing $b=a_1$ and $c=a_2$, the rational homology exact sequence of $(W_\infty,\partial W_\infty)$ from $H_3(W_\infty;\Q)=0$ to $H_0(W_\infty,\partial W_\infty;\Q)=0$ has eleven terms of $\Q$-dimensions
\begin{equation}\label{eq:pair-dims}
  0 \to 1 \xrightarrow{\partial_3} d \xrightarrow{\iota_2} c \xrightarrow{j_2} b \xrightarrow{\partial_2} 2dg \xrightarrow{\iota_1} b \xrightarrow{j_1} c \xrightarrow{\partial_1} d \xrightarrow{\iota_0} 1 \to 0.
\end{equation}
Taking alternating dimension sums from the left end and from the right end of~\eqref{eq:pair-dims} gives $\rk(\partial_2)=b-c+d-1=\rk(\iota_1)$. Since $\rk(\partial_2)+\rk(\iota_1)=\dim_{\Q}H_1(\partial W_\infty;\Q)=2dg$, we obtain $\rk(\iota_1)=dg$. Because $\partial W_\infty=\bigsqcup_{j=0}^{d-1}\tau^j M_{\infty,0}$ and $\tau_*$ is a linear automorphism of $H_1(W_\infty;\Q)$, all $d$ subspaces $\iota_1(H_1(\tau^j M_{\infty,0};\Q))=\tau_*^j(\iota_1(H_1(M_{\infty,0};\Q)))$ have the same dimension $s\coloneqq\dim_{\Q}\iota_1(H_1(M_{\infty,0};\Q))$. Thus $ds\ge\rk(\iota_1)=dg$, and $d\ge 1$ gives $s\ge g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive-deficiency}]
Since $D_2 G\le D_1 G=\ker\psi$ and $i^{-1}(D_1 G)=\ker(\psi\circ i)=\pi_1(\Sigma_g)=[\pi,\pi]$, every normal subgroup $J\trianglelefteq\pi$ with $J\le J_2(D)=i^{-1}(D_2 G)$ satisfies $J\le[\pi,\pi]$, whence $(\pi/J)_{\mathrm{ab}}\cong\pi_{\mathrm{ab}}\cong\Z$ and $[\pi/J,\pi/J]=\pi_1(\Sigma_g)/J$. Under the identification $\pi_1(W_\infty)=D_1 G$, the map $\pi_1(\Sigma_g)=\pi_1(M_{\infty,0})\to D_1 G\to H_1(D_1 G;\Q)=H_1(W_\infty;\Q)$ has kernel $i^{-1}(D_2 G)=J_2(D)\ge J$. It descends to $\pi_1(\Sigma_g)/J$. Since the codomain is a rational vector space, the induced linear map on surface homology factors as
\[
 H_1(\Sigma_g;\Q)\twoheadrightarrow H_1(\pi_1(\Sigma_g)/J;\Q)
 \longrightarrow H_1(W_\infty;\Q).
\]
Its image is the rational span of the original group image. By Lemma~\ref{lem:cyclic-cover-rank} this span has dimension $s\ge g$. The middle term therefore has dimension $b_1([\pi/J,\pi/J];\Q)\ge g$.

If $\pi/J$ admits a finite presentation with $u$ generators and $v$ relators of positive deficiency $u-v\ge 1$, then $u-v\le b_1(\pi/J;\Q)=1$ forces $u-v=1$, so $\pi/J$ satisfies Theorem~\ref{thm:prescribed-kernel}(b) and $J$ is a handlebody kernel. Conversely, if $J$ is a handlebody kernel, Theorem~\ref{thm:prescribed-kernel} shows that $\pi/J$ has a finite presentation of deficiency $1>0$. Both $J_\omega(D)=i^{-1}(D_\omega G)$ and $\ker(i)=i^{-1}(\{1\})$ lie in $J_2(D)=i^{-1}(D_2 G)$, yielding the final specialization.
\end{proof}

\section{Prime-summand pairing and rational-ball local modifications}\label{sec:modifications}

We now deduce Corollary~\ref{cor:pairing} and prove Theorem~\ref{thm:local-modifications}.

\begin{proof}[Proof of Corollary~\ref{cor:pairing}]
First verify the $p$-adic sufficient condition in the statement: if $\Delta_{K_j}(t)\in\Z[t^{\pm 1}]$ had a divisor $f(t)f(t^{-1})$ in $\Z[t^{\pm 1}]$ for a nonzero nonunit $f\in\Z[t^{\pm 1}]$, then $|\Delta_{K_j}(1)|=1$ implies $|f(1)|=1$, so $f$ cannot be a constant multiple of a monomial $t^k$; thus $f(t)$ has positive Laurent breadth and remains a nonconstant reciprocal norm factor in $\Q_{p_j}[t^{\pm 1}]$ at every prime $p_j$.

Equivalence of~\textup{(i)} and~\textup{(ii)} holds by Theorem~\ref{thm:prescribed-kernel}, and either condition implies that $K$ bounds a smooth homotopy-ribbon disk in a smooth homotopy four-ball. By Miyazaki's theorem~\cite[Theorem~5.5]{Miy94} as restated with explicit orientation conventions by Abe and Tagami~\cite[Theorem~4.1]{AT16} (compare also Agol and Ren~\cite[Theorem~1.13]{AR26}), homotopy-ribbonness of $K=K_1\#\cdots\#K_n$ under the stated no-norm condition on $\Delta_{K_1},\dots,\Delta_{K_n}$ forces~\textup{(iii)}. Assuming~\textup{(iii)}, each oriented mirror-reverse pair $K_r\#(-K_r)$ bounds the classical smooth spun-arc ribbon disk in $B^4$, and boundary connected sums of smooth ribbon disks in $B^4$ yield a smooth ribbon disk for $K$ in $B^4$, proving~\textup{(iv)}. Finally, assuming~\textup{(iv)}, a smooth ribbon disk $D\subset B^4$ admits a handle decomposition of its exterior $B^4\setminus\operatorname{int}\overline{\nu}(D)$ without three- or four-handles (by turning a ribbon-immersion movie upside down), so $\pi_1(E_K)\onto\pi_1(B^4\setminus\operatorname{int}\overline{\nu}(D))$ is surjective; hence $K$ is homotopy-ribbon in $B^4$, and Theorem~\ref{thm:prescribed-kernel} gives~\textup{(i)} and~\textup{(ii)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local-modifications}]
\emph{Step~1: Amalgamated exterior group and part~\textup{(1)}.}
Let $D\subset V$ be a rational-ball disk with exterior $W$, group $B=\pi_1(W)$, boundary map $i\colon\pi\to B$, and meridian $\mu=i(\mu_K)\in B$. Choose a small product four-ball $(B_0^4,B_0^4\cap D)\cong(D^2\times D^2,D^2\times\{0\})$ in $\operatorname{int}(V)$ adjacent to the basepoint meridian collar of $\partial D=K$, and let $(D^4,D_S)=(S^4,S)\setminus\operatorname{int}(B_1^4)$ be the complementary ball-disk pair of a smooth two-knot $S\subset S^4$ with exterior $E_S=S^4\setminus\operatorname{int}\overline{\nu}(S)$, group $G_S=\pi_1(E_S)$, and meridian $t_S\in G_S$ generating $H_1(G_S;\Z)\cong\Z$. In the standard model $(D^2_x\times D^2_y,D^2_x\times\{0\})$, the exterior $D^2_x\times(D^2_y\setminus\operatorname{int}D^2_{1/2})\cong D^2\times S^1\times[1/2,1]$ deformation retracts strongly onto its boundary interface $Y_{\mathrm{int}}=S^3\setminus\operatorname{int}\overline{\nu}_{S^3}(U_1)\cong D^2\times S^1$, carrying the unknot meridian in $Y_{\mathrm{int}}$ to $\mu$ and $t_S$ respectively. Because $[\mu]\neq 0$ in $H_1(W;\Q)$ (Lemma~\ref{lem:zero-framing}), both $\mu\in B$ and $t_S\in G_S$ have infinite order. Replacing $(B_0^4,B_0^4\cap D)$ by $(D^4,D_S)$ yields $D\#S\subset V$ with unchanged boundary marking and, by Seifert--van Kampen along $Y_{\mathrm{int}}$, exterior group
\[
  G' = \pi_1(W') \cong B *_{\langle\mu=t_S\rangle} G_S,\qquad i'=\iota_B\circ i,
\]
where $\iota_B\colon B\hookrightarrow G'$ is the first-factor inclusion.

Write $G_S=K_S\rtimes\langle t_S\rangle$ with $K_S=\ker(G_S\onto H_1(G_S;\Z))=\,[G_S,G_S]$. Because $\operatorname{id}_B\colon B\to B$ and the homomorphism $G_S\to B$ killing $K_S$ and sending $t_S\mapsto\mu$ agree on $\langle\mu=t_S\rangle$, they define a retraction $r_B\colon G'\onto B$ with $r_B\circ\iota_B=\operatorname{id}_B$ and $\ker(r_B)=\langle\!\langle K_S\rangle\!\rangle_{G'}$. By functoriality of the rational derived series~\eqref{eq:rational-derived}, $\iota_B(D_n B)\subseteq D_n G'$ and $r_B(D_n G')\subseteq D_n B$ for every $n\ge 0$; thus $b\in D_n B\Leftrightarrow\iota_B(b)\in D_n G'$ ($b\in B$), giving $\iota_B^{-1}(D_n G')=D_n B$ for all $n\ge 0$ and $\iota_B^{-1}(D_\omega G')=D_\omega B$. Taking preimages under $i$ yields $(i')^{-1}(D_n G')=i^{-1}(D_n B)$ and $(i')^{-1}(D_\omega G')=i^{-1}(D_\omega B)$, proving~\textup{(1)}.

\emph{Step~2: Zeeman twist-spin groups for $m=2$ and $m=6$.}
Let $B_m=\pi_1(S^4\setminus\operatorname{int}\overline{\nu}(S_m))$ be the exterior group of the $m$-twist-spun trefoil $S_m\subset S^4$ ($m\ge 1$) with meridian $t$. By Zeeman's fibration theorem~\cite[Section~6]{Zee65}, $B_m\cong U_m\rtimes_\alpha\langle t\rangle$ where $U_m$ is the fundamental group of the punctured $m$-fold cyclic branched cover of $(S^3,K_{3,2})$ and $\alpha$ is the deck action induced by $t$. Take the basepoint at the branch locus on the puncture boundary, so the angular loop is meridional. Choose the deck generator compatibly with that loop. Reversing the sign replaces the automorphism by its inverse, leaving both fixed-power quotients unchanged and using the inverse action in the shift below. In the trefoil group $\langle t,y\mid tyt=yty\rangle$ (where $t$ and $y$ have height $1$), setting $a_j=t^j y t^{-j-1}$ ($j\in\Z$) gives $t a_j t^{-1}=a_{j+1}$, and substituting $y=a_0 t$ into $tyt=yty$ yields $a_1 t^3=a_0 a_2 t^3$, i.e.\ $a_{j+2}=a_j^{-1}a_{j+1}$. Passing to the $m$-fold cyclic cover and killing the meridian $m$-th power $t^m$ imposes $a_{j+m}=a_j$ for all $j\in\Z$. Thus $U_m$ is generated by $a=a_0$ and $b=a_1$ subject to $\varphi^m(a)=a$ and $\varphi^m(b)=b$, where $\varphi\in\Aut(F(a,b))$ is defined by
\begin{equation}\label{eq:zeeman-aut}
  \varphi(a)=b,\qquad \varphi(b)=a^{-1}b,
\end{equation}
and $\alpha\in\Aut(U_m)$ is induced by $\varphi$.
\begin{itemize}
  \item For $m=2$, $\varphi^2(a)=a^{-1}b$ and $\varphi^2(b)=b^{-1}a^{-1}b$; imposing $\varphi^2(a)=a$ and $\varphi^2(b)=b$ gives $b=a^2$ and $a^3=1$, so $U_2=\langle a\mid a^3=1\rangle\cong C_3$ with $\alpha(a)=a^2=a^{-1}$.
  \item For $m=6$, direct iteration of~\eqref{eq:zeeman-aut} in $F(a,b)$ gives
  \[
    \varphi^6(a)=c a c^{-1},\qquad \varphi^6(b)=c b c^{-1},\qquad c\coloneqq b^{-1}a b a^{-1}=b^{-1}[a,b]b,
  \]
  where $[a,b]=aba^{-1}b^{-1}$. If $c$ commutes with $a$ and $b$, then $[a,b]=bcb^{-1}=c$ is central; conversely, if $[a,b]$ is central, then $c=b^{-1}[a,b]b=[a,b]$ commutes with $a$ and $b$. Hence $U_6\cong\langle a,b\mid [[a,b],a]=[[a,b],b]=1\rangle\cong\Heis_3(\Z)$, the integral Heisenberg group (faithfully represented by upper unitriangular $3\times 3$ integer matrices, with normal forms $a^u b^v[a,b]^w$). Because $\Heis_3(\R)/\Heis_3(\Z)$ is a closed orientable aspherical three-manifold, $H^3(U_6;\Q)\cong\Q\neq 0$, so $\cd_{\Q}U_6=3$.
\end{itemize}

\emph{Step~3: Cyclic-shift targets over rational balls and parts~\textup{(2)}--\textup{(3)}.}
In a general rational homology four-ball $V$, the meridian $\mu\in B$ need not be primitive in $B_{\mathrm{ab}}$. By Lemma~\ref{lem:zero-framing}, choose the primitive epimorphism $\chi_B\colon B\onto\Z$ with $d\coloneqq\chi_B(\mu)>0$. For $m\in\{2,6\}$, define the cyclic-shift semidirect product
\begin{equation}\label{eq:cyclic-shift-target}
  T_m \coloneqq U_m^d \rtimes_\beta \langle s\rangle,\qquad \beta(u_1,u_2,\dots,u_d)=\bigl(\alpha(u_d),u_1,\dots,u_{d-1}\bigr).
\end{equation}
Observe that $\beta^d(u_1,\dots,u_d)=(\alpha(u_1),\dots,\alpha(u_d))$. Sending $b\in B$ to $s^{\chi_B(b)}$, $u\in U_m$ to $((u,1,\dots,1),1)$, and $t\in B_m$ to $s^d$ respects $t u t^{-1}=\alpha(u)$ (since $s^d(u,1,\dots,1)s^{-d}=\beta^d(u,1,\dots,1)=(\alpha(u),1,\dots,1)$) and agrees on $\mu=t\mapsto s^d$, defining a homomorphism $\Phi_m\colon G'=B*_{\langle\mu=t\rangle}B_m\to T_m$. Moreover, $\Phi_m(u\cdot t^\ell)=((u,1,\dots,1),s^{d\ell})$ is trivial if and only if $d\ell=0$ (so $\ell=0$, as $d>0$) and $u=1$; thus $\Phi_m|_{B_m}\colon B_m\hookrightarrow T_m$ is injective.

Now set $m=2$. Suppose $\rho\colon B\onto\Gamma$ satisfies~\eqref{eq:cond-R}. Consider $\rho'=\rho\circ r_B\colon G'\onto\Gamma$. Here $\ker(r_B)=\langle\!\langle C_3\rangle\!\rangle_{G'}$ is generated by elements of order~$3$, so $H_1(\ker r_B;\Q)=0$; from the exact sequence $1\to\ker(r_B)\to\ker(\rho')\to\ker(\rho)\to 1$, the five-term homology sequence $H_1(\ker r_B;\Q)_{\ker\rho}\to H_1(\ker\rho';\Q)\to H_1(\ker\rho;\Q)\to 0$ gives $H_1(\ker\rho';\Q)=0$, so $\rho'$ satisfies~\eqref{eq:cond-R} with $\rho'\circ i'=\rho\circ i$. Conversely, if $\tilde{\rho}\colon G'\onto\widetilde{\Gamma}$ satisfies~\eqref{eq:cond-R}, torsion-freeness of the locally indicable group $\widetilde{\Gamma}$ forces $\tilde{\rho}(C_3)=\{1\}$, so $\ker(r_B)\subseteq\ker(\tilde{\rho})$ and $\tilde{\rho}=\bar{\rho}\circ r_B$ for an epimorphism $\bar{\rho}\colon B\onto\widetilde{\Gamma}$ whose kernel $r_B(\ker\tilde{\rho})$ is a quotient of $\ker\tilde{\rho}$ and hence satisfies $H_1(\ker\bar{\rho};\Q)=0$. Thus $D\#S_2$ satisfies~\eqref{eq:cond-R} if and only if $D$ does. On the other hand, $T_2=C_3^d\rtimes_\beta\langle s\rangle$ is metabelian ($T_2^{(2)}=\{1\}$), so every perfect normal subgroup $P=[P,P]\trianglelefteq G'$ satisfies $\Phi_2(P)\subseteq T_2^{(2)}=\{1\}$. Hence $\Phi_2$ factors through $G'/P$, and injectivity of $\Phi_2|_{B_2}$ embeds $C_3$ into $G'/P$, preventing $G'/P$ from being torsion-free or locally indicable. This proves~\textup{(2)}.

Finally, set $m=6$. The group $T_6=U_6^d\rtimes_\beta\langle s\rangle$ admits the normal filtration $T_6\trianglerighteq U_6^d\trianglerighteq Z(U_6)^d\trianglerighteq\{1\}$ whose successive quotients $\Z$, $\Z^{2d}$, and $\Z^d$ are all torsion-free abelian; hence $D_3 T_6=\{1\}$. For \emph{every} epimorphism $q\colon G'\onto\Gamma$ whose kernel $P=\ker q$ satisfies $H_1(P;\Q)=0$, we have $H_1(\Phi_6(P);\Q)=0$ and therefore $\Phi_6(P)\subseteq D_3 T_6=\{1\}$. Thus $\Phi_6$ factors through $\Gamma$, and injectivity of $\Phi_6|_{B_6}$ embeds $U_6\cong\Heis_3(\Z)$ into $\Gamma$, forcing $\cd_{\Q}\Gamma\ge\cd_{\Q}U_6=3$. Consequently no quotient of $G'$ satisfies~\eqref{eq:cond-R}, proving~\textup{(3)}.
\end{proof}

\section{Scope boundaries, verification, and reproducibility}\label{sec:checks}

\subsection{Conditional results, supplementary examples and open questions}\label{subsec:boundaries}

As noted in Section~\ref{sec:methods}, we separate three categories of statements from the unconditional theorems proved in Sections~\ref{sec:presentation}--\ref{sec:modifications}. First, we record a sufficient condition for~\eqref{eq:cond-R} that is conditional on the unrefereed December~2026 Whitehead-asphericity preprint of Bartholdi, Ionin, Kuzminskiy, and Mikhailov~\cite{BIKM26}.

\begin{proposition}[{Conditional on~\cite[Corollary~B]{BIKM26}}]\leavevmode\label{prop:whitehead-conditional}
Assume Corollary~B of~\cite{BIKM26}: every connected subcomplex of a contractible CW complex of dimension at most two is aspherical with locally indicable fundamental group. Let $D\subset V$ be a rational-ball disk for an oriented knot $K\subset S^3$ with exterior group $G=\pi_1(W)$, and let $\rho\colon G\onto\Gamma$ be an epimorphism with $H_1(\ker\rho;\Q)=0$. If $\Gamma$ admits a finite presentation of deficiency one and is normally generated by a single element, then $\rho$ satisfies~\eqref{eq:cond-R}.
\end{proposition}

\begin{proof}
Let $K_\Gamma$ be the standard finite presentation two-complex of a deficiency-one presentation $\langle x_1,\dots,x_{n+1}\mid r_1,\dots,r_n\rangle$ of $\Gamma$ (one vertex, $n+1$ edges, and $n$ two-cells), and attach one additional two-cell $e^2_w$ along a word $w$ representing a single normal generator of $\Gamma$ to form the finite connected two-complex $L=K_\Gamma\cup e^2_w$. Then $\pi_1(L)\cong\Gamma/\langle\!\langle w\rangle\!\rangle_\Gamma=\{1\}$, so $H_1(L;\Z)=0$. Because $L$ has Euler characteristic $\chi(L)=1-(n+1)+(n+1)=1$ and no cells in dimension above two, $H_2(L;\Z)$ is free abelian of rank $\chi(L)-1+\rk H_1(L;\Z)=0$. By Whitehead's theorem, the simply connected acyclic CW complex $L$ is contractible. Applying the assumed Corollary~B of~\cite{BIKM26} to the subcomplex $K_\Gamma\subset L$ shows that $\Gamma=\pi_1(K_\Gamma)$ is locally indicable and that $K_\Gamma$ is aspherical, whence $\cd_{\Q}\Gamma\le\cd_{\Z}\Gamma\le 2$. Combined with $H_1(\ker\rho;\Q)=0$, this gives~\eqref{eq:cond-R}.
\end{proof}

\begin{remark}[Supplementary quantifier deductions held outside the main theorems]\label{rem:unreviewed-controls}
These observations are separate from the arguments of Sections~\ref{sec:presentation}--\ref{sec:modifications}. We make no priority claim for them.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Distinct canonical kernels sharing $J_2$.} For the square knot $Q=K_{3,2}\#(-K_{3,2})$, Meier and Zupan~\cite[Section~2.1]{MZtwist} and Meier and Miller~\cite[Section~3 and Theorem~3.2]{MM25} study twist-spun product ribbon disks $D_n\subset B^4$ ($n\in\Z$) whose exterior groups all identify with the trefoil group $P=F(a,b)\rtimes_\varphi\langle\mu\rangle$ ($\varphi$ as in~\eqref{eq:zeeman-aut}, satisfying~\eqref{eq:cond-R} via $\rho=\operatorname{id}_P$ and $D_\omega P=\{1\}$), with the product marking. Indeed the untwisted exterior is a product of an arc exterior with an interval. Trivializing the rotation identifies each twisted exterior with that product. A base path to the moving side winds $n$ times around the meridian on the separating annulus, with the sign chosen to count positive winding, while the stationary path is fixed. Thus the two summands of $\pi_1(E_Q)=P*_{\langle\mu\rangle}P$ map to $P$ by $\operatorname{id}_P$ and $\Inn(\mu^n)$ (killing $\lambda_Q=\lambda_1\lambda_2^{-1}$ since $\mu$ centralizes $\lambda$, hence descending to $i_n\colon\pi\onto P$). At $n=6k$ ($k\in\Z$), $\varphi^{6k}=\Inn(c^k)$ with $c=b^{-1}[a,b]b\in[F(a,b),F(a,b)]=D_2 P$, so $\Inn(\mu^{6k})$ acts trivially on $P/D_2 P$ and $J_2(D_{6k})=i_{6k}^{-1}(D_2 P)$ is independent of $k$. The kernels $J_\omega(D_{6k})=\ker(i_{6k})$ are pairwise distinct across $k\in\Z$: equality $\ker(i_{6k})=\ker(i_{6\ell})$ would induce $\theta\in\Aut(P)$ with $\theta\circ i_{6k}=i_{6\ell}$, which forces $\theta=\operatorname{id}_P$ on the first summand and then $c^{k-\ell}\in Z(F(a,b))=\{1\}$ on the second summand, so $k=\ell$. For a fixed $D_0$, all these distinct handlebody kernels lie in the common $J_2(D_0)$. Only one of them is $J_\omega(D_0)$.
  \item \emph{Rational sliceness without~\eqref{eq:cond-R} in genus one.} For any genus-one fibered knot $K\subset S^3$, the closed fiber is $T^2$ with $\pi_1(T^2)\cong\Z^2$ and monodromy $A\in\mathrm{SL}_2(\Z)$ satisfying $\det(I-A)=\pm 1$. No one-dimensional $A$-invariant $\Q$-subspace of $\Q^2$ exists, since a rational eigenvalue $\lambda$ of $A\in\mathrm{SL}_2(\Z)$ would satisfy $\lambda\in\{\pm 1\}$, giving $\det(I-A)\in\{0,4\}$. For any rational-ball disk $D\subset V$ of $K$, the map $\iota_{1,0}\colon H_1(T^2;\Q)\to H_1(W_\infty;\Q)=H_1(D_1 G;\Q)$ of Lemma~\ref{lem:cyclic-cover-rank} is nonzero (as $\rk\iota_{1,0}\ge g=1$) and satisfies $\iota_{1,0}\circ A=\tau_*^d\circ\iota_{1,0}$ with compatible choices of monodromy and deck generator. Because $\tau_*^d$ is invertible, $\ker\iota_{1,0}$ is $A$-invariant and hence zero. Injectivity of $\pi_1(T^2)\cong\Z^2\hookrightarrow H_1(T^2;\Q)\hookrightarrow H_1(D_1 G;\Q)$ implies $J_2(D)=i^{-1}(D_2 G)=\{1\}$. Every rationally perfect subgroup lies in each rational derived term by induction. Consequently $i\colon\pi\hookrightarrow G$ is injective and $\pi\cong\Z^2\rtimes_A\Z$---the group of an aspherical closed three-manifold, of $\cd_{\Q}\pi=3$---embeds into every quotient of $G$ by a rationally perfect normal subgroup, ruling out~\eqref{eq:cond-R}. In particular, the figure-eight knot $4_1$ bounds a smooth disk in a smooth rational homology four-ball with boundary $S^3$ by the construction of Akbulut and Larson~\cite[Section~3, Figures~6--7]{AL18} (see also the related rational ball of Fintushel and Stern~\cite{FS84}), showing that rational sliceness of a fibered knot does not imply existence of an $\textup{(R)}$-admissible disk.
\end{enumerate}
\end{remark}

\begin{remark}[Withheld universal and related-route claims]\label{rem:open-universal}
Whether every smoothly slice fibered knot in $S^3$ bounds some $\textup{(R)}$-admissible disk---equivalently, admits a deficiency-one quotient satisfying Theorem~\ref{thm:prescribed-kernel}(b)---remains open here, as does whether every smooth homotopy-ribbon fibered knot bounds a smooth ribbon disk in the standard four-ball $B^4$ outside special classes such as Corollary~\ref{cor:pairing}. Yaromych~\cite[Theorem~A]{Yar26} considers an integral homology ball under the hypothesis that the boundary fibration extends across the disk exterior. We do not use that preprint. Theorem~\ref{thm:prescribed-kernel} imposes no fibration on $W$. Theorem~\ref{thm:local-modifications}(3) demonstrates that~\eqref{eq:cond-R} cannot be applied to an arbitrarily chosen slice disk without selecting or modifying the disk first. Likewise, neither fixed-knot page-rigidity certificates on surjectively marked homotopy-ribbon exteriors nor unverified pro-$p$ cyclic-cover splitting proposals supply a quotient satisfying~\eqref{eq:cond-R} from smooth sliceness alone.
\end{remark}

\subsection{Algebraic controls, formal scope, and reproducibility}\label{subsec:repro}

Table~\ref{tab:controls} lists algebraic examples. Its last two rows include general conclusions proved in Section~\ref{sec:modifications}. The following constructions explain how both proper-image cases arise.

\begin{table}[ht]
\centering
\caption{Algebraic sanity and sharpness controls for condition~\eqref{eq:cond-R} and presentation certificates.}\label{tab:controls}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\toprule
Control & Group or presentation data & Verified outcome \\
\midrule
Torsion failure (Lem.~\ref{lem:aug-inj}) & $C_3$: $b=1+a+a^2$, $\epsilon(b)=3$ & $(1-a)b=0$ ($\ker\neq 0$) \\
Non-indicable failure & $S_3$: $b=1+s$ ($s=(12)$), $\epsilon(b)=2$ & $(1-s)b=0$ ($\ker\neq 0$) \\
Nonprimitive height $d\ge 2$ & $\Gamma=\Z$, $H=d\Z$, $\theta_d=\sum_{j=0}^{d-1}t^j$ & $\epsilon(\theta_d)=d$: $\Q$-iso, not $\Z$-iso \\
Infinite-index defect $N$ & $\langle x,y\mid xyx=yxy\rangle$, $H=\langle x\rangle$ & $\theta=x-1-yx$, $\epsilon(\theta)=-1$ \\
Rank drop without $b_1\ge g$ & $H=\pi/[\pi,\pi]\cong\Z$ ($g\ge 1$) & Def.\ $1$, $b_1([H,H];\Q)=0<g$ \\
Deficiency-one spans & $F_r\rtimes_P\Z$ ($r=0,2,4,5$) & $\deg\det(tI_r-P_{\mathrm{ab}})=0,2,4,5$ \\
Genus-$4$ intertwining & $T\colon F_8\onto F_4$, $\ell=\mathtt{hcHBAEfadgebGFDC}$ & $T(\ell)=1$, $T\circ H_8=P_4\circ T$ \\
Two-twist trefoil ($m=2$) & $\varphi^2=(a^{-1}b,\,b^{-1}a^{-1}b)$ & $U_2\cong C_3$, $T_2^{(2)}=\{1\}$ ($\forall d\ge 1$) \\
Six-twist trefoil ($m=6$) & $\varphi^6=\Inn(b^{-1}aba^{-1})$ on $F(a,b)$ & $U_6\cong\Heis_3(\Z)$, $D_3 T_6=\{1\}$ \\
\bottomrule
\end{tabular}
\end{table}

For finite index $d\ge2$, remove the interior of a tubular neighborhood of an embedded circle of degree $d$ in $S^1\times S^3$ (take its second coordinate embedded). The complement $X$ has $\pi_1 X=\Z$ by general position. It has the rational homology of a circle. Indeed the relative homology of $(S^1\times S^3,X)$ is that of the circle shifted up by three by excision and the Thom isomorphism. The maps from absolute homology in degrees four and three have degrees $1$ and $\pm d$ by orientation and intersection, respectively. Fill $X$ with $D^2\times S^2$ along $S^1\times S^2$ using the product marking. The map from the interface to the two pieces on rational first and second homology is an isomorphism in each degree, so the result is a rational homology four-sphere. Puncture the core sphere at a standard ball to obtain an unknot disk in a rational ball. Puncturing preserves the exterior group by the interface argument of Section~\ref{sec:modifications}. The identity quotient satisfies~\eqref{eq:cond-R} with boundary image $d\Z$. In $\Q[t^{\pm1}]$ the augmentation kernel of $\Q[\Z/d\Z]$ is generated by $t-1$ with annihilator $(\theta_d)$, where $\theta_d=(t^d-1)/(t-1)$.

For infinite index, puncture the ordinary spun trefoil. The spun exterior is assembled from the arc exterior times $S^1$ and the separating annulus times $D^2$ along the annulus times $S^1$. Van Kampen kills just the spinning circle, leaving the trefoil group, with meridional boundary image. The group is $F_2\rtimes\Z$ by the recurrence in Section~\ref{sec:modifications} before imposing any period. Thus the identity quotient satisfies~\eqref{eq:cond-R}, and the meridian subgroup has infinite index. The remaining checks are as follows.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Write $R=\Q[\Gamma]$ for the trefoil group ring in Table~\ref{tab:controls}. The module $N$ is the augmentation ideal modulo $R(x-1)$ and is generated by the class of $y-1$. In the universal cover of the presentation complex the boundary into degree zero is the row-coordinate map $(u,v)\mapsto u(x-1)+v(y-1)$. Its kernel is generated by the single Fox row $(1+xy-y,x-1-yx)$ since the cover is simply connected. Indeed multiplying out gives $xyx-yxy=0$. Projecting to the second coordinate gives precisely the relations on $y-1$ modulo $R(x-1)$. Right multiplication by $\theta=x-1-yx$ is injective by Lemma~\ref{lem:aug-inj}, since $\epsilon(\theta)=-1$. This gives a free resolution of $N$ of length one as in~\eqref{eq:N-res}, after switching sides.
  \item For the four free-by-cyclic deficiency-one targets $F_r\rtimes_P\Z$---the unknot ($r=0$, $\det=1$), the square-knot target ($r=2$, $P=(b,a^{-1}b)$, $\det(tI_2-P_{\mathrm{ab}})=1-t+t^2$), the genus-$4$ target ($r=4$, $P=(\mathtt{b},\mathtt{c},\mathtt{d},\mathtt{dCCbAbcdCCdd})$, $\det(tI_4-P_{\mathrm{ab}})=1-2t+3t^2-4t^3+t^4$), and the genus-$5$ target ($r=5$, $P=(\mathtt{b},\mathtt{c},\mathtt{d},\mathtt{e},\mathtt{eaDe})$, $\det(tI_5-P_{\mathrm{ab}})=-1+t^3-2t^4+t^5$)---each characteristic polynomial is monic with $|\Delta(1)|=1$ and span $r$. Each positive-rank substitution is an automorphism since the last image contains the missing generator just once, with exponent $\pm1$. Use capitals for inverses. In the rank-eight example the map $T\colon F_8\onto F_4$ mapping $(a,\dots,h)$ to $(\mathtt{D},1,1,\mathtt{c},1,1,\mathtt{cDCBaBccD},\mathtt{Bc})$ kills $\ell=\mathtt{hcHBAEfadgebGFDC}$ and sends $(\mathtt{dHdADgADH},\mathtt{dH},\mathtt d,\mathtt A)$ to the ordered basis. The images under $H_8$ of the generators $a$ through $h$, in order, are
\[
\begin{array}{l}
\mathtt{adgeacAbGFDCadgeacdfgBaCAEGDA}\\
\mathtt{adgeacAbGFDCAEGFhCHfgf}\\
\mathtt{adgeacAbGFhcHffgBaCAEGDA}\\
\mathtt{adgeacAbGFFhCHfgBaCAEGDAcdfgBaCAEGDA}\\
\mathtt{FeacdfgBaCAEGDA}\\
\mathtt{FeaadFhCHfgBaCAEGDAcdfgBaCAEGDA}\\
\mathtt{adgeacAbGFDCadgeacAbGFhcHfDAAEfadgeaHfgf}\\
\mathtt{fgBaCAEGDA}.
\end{array}
\]
Free reduction on those eight generators gives $T H_8=P_4 T$. Inverting the final generator image of $P_4$ breaks this equality. The word identities alone make no geometric identification.
  \item Iterate $\varphi(a)=b$, $\varphi(b)=a^{-1}b$ six times with free reduction and compare both outputs with conjugation by $\mathtt{BabA}$. For $d\in\{1,2,3,5,11\}$ test $\beta^d$ on first-coordinate inputs, using all elements of $C_3$ and the integral unitriangular matrices with entries $(u_{12},u_{23},u_{13})$ equal to $(1,0,0),(0,1,0),(2,-1,3)$. The Heisenberg action on those entries is $(x,y,z)\mapsto(-y,x+y,z-xy-y(y+1)/2)$. These are sample checks. The embedding and the two series bounds for every $d$ follow from the proof of Theorem~\ref{thm:local-modifications}.
\end{enumerate}
The calculations check signs, conventions and examples. None of the general results depends on extrapolation from a finite test.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}